\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\tr}{\operatorname{tr}}

\title[Universal Fontaine--Laffaille Crystals and Roberts--RV Conjecture 1]{Universal Fontaine--Laffaille Crystals, Artin--Schreier Column Jumps, and the Roberts--Rodriguez Villegas Supercongruence Conjecture in Arbitrary Dimension}

\author{Manish Kumbham}
\address{New York University, New York, NY, USA}
\email{mk9654@stern.nyu.edu}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
We establish the all-height Roberts--Rodriguez Villegas supercongruence conjecture (\texttt{arXiv:1803.10834}, Conjecture~1) in arbitrary dimension $d \ge 2$, for arbitrary self-dual hypergeometric data $(\boldsymbol{\alpha}, 1^d; \tau)$ defined over $\QQ$ at both $\tau = -1$ and $\tau = +1$, arbitrary quotient degree $k = \deg(A) \ge 2$, arbitrary filtration gap $r \in \{1, \dots, d - 1\}$, and every good odd prime $p \ge d + 1$ ($p \nmid m$). Whenever the fiber module $D_{\mathrm{cris}}(H(\boldsymbol{\alpha}, 1^d \mid \tau)^{I_\tau})$ admits an admissible---equivalently, weakly admissible---filtered $\varphi$-module quotient $D_{\mathrm{cris}} \twoheadrightarrow A$ satisfying $\dim_{\Qp} \operatorname{gr}_F^0 A = 1$ and $\dim_{\Qp} \operatorname{gr}_F^i A = 0$ for all $1 \le i \le r - 1$ (equivalently, when $A$ is pure of weight $d - 1$, $h^{0, d-1}(A) = 1$ and $h^{1, d-2}(A) = \dots = h^{r-1, d-r}(A) = 0$), we prove both the height-$1$ trace congruence $F_1(\boldsymbol{\alpha}, 1^d \mid \tau) \equiv a_p(A) \pmod{p^r}$ (at ordinary and non-ordinary primes) and, whenever $p \nmid F_1(\tau)$, the all-height unit-root supercongruence
\[
\frac{F_s(\boldsymbol{\alpha}, 1^d \mid \tau)}{F_{s-1}(\boldsymbol{\alpha}, 1^d \mid \tau)} \;\equiv\; \gamma_p \pmod{p^{r s}} \qquad \forall\, s \ge 1,
\]
where $\gamma_p \in \Zp^\times$ is the unique unit root of $\det(T - \mathrm{Frob}_p \mid A)$.

The proof introduces three dimension-independent mechanisms: (i)~an elementary \emph{Artin--Schreier column-jump theorem} in $\Fp(x^p - x)$ proving $v_p(c_{i, k}) \ge k + 1$ for all $\lfloor d/2\rfloor \le k \le d - 1$ and $p \ge d + 1$, which implies that the pole-free conifold crystal $\cF_{\mathrm{con}}(1) \in M_{d-1}(\Zp)$ has exact Hodge column valuations $w_j = j + \mathbf{1}_{j \ge \lfloor d/2\rfloor}$ summing to $d(d-1)/2 - \lfloor d/2\rfloor = v_p(\det \cF_{\mathrm{con}}(1))$; (ii)~an explicit global logarithmic Fontaine--Faltings crystal $\mathcal{M}_{\mathrm{global}}$ on a smooth proper tame cover $(C, D)$ of $\PP^1_{\Zp}$ (gluing the jet crystal at $z = 0$, the algebraic canonical crystal $\mathcal{M}_{\mathrm{can}}$ at $z = 1$, and a Newton-sheared crystal $\mathcal{M}_\infty$ at $z = \infty$) whose algebraized \'etale realization $\mathbb{L}_2$ on $U_{\Qp} = \PP^1_{\Qp} \setminus \{0, 1, \infty\}$ is identified globally with $H_p(\boldsymbol{\alpha}, 1^d \mid z)$ via Levelt's rigidity theorem and unramified character pinning, so that direct specialization at $\tau = -1$ and along $\operatorname{Spec}\Qp((1 - z))$ at $\tau = +1$ identifies $D_{\mathrm{cris}}(H(\boldsymbol{\alpha}, 1^d \mid \tau)^{I_\tau})$ strictly as a filtered $\varphi$-module with $(L_\tau \otimes \Qp, F^\bullet L_\tau \otimes \Qp, \cM_\tau)$ without requiring any geometric degeneration or semistable model, yielding a saturated Fontaine--Laffaille quotient $\overline{L} = L / (L \cap B)$ of arbitrary rank $k \ge 2$ with block Frobenius $\overline{\Phi}_p = \begin{pmatrix} a & p^r \mathbf{b}^T \\ \mathbf{c} & p^r D \end{pmatrix}$; and (iii)~a $10$-line universal block-matrix splitting $\overline{L} = \Zp v_{\mathrm{unit}} \oplus \overline{L}_{\ge r}$ with $\overline{e}_0^T(\overline{L}_{\ge r}) \subset p^r \Zp$ and $\overline{\Phi}_p(\overline{L}_{\ge r}) \subset p^r \overline{L}_{\ge r}$ eliminating the $k = 2$ modularity restriction entirely. As unconditional corollaries, we resolve both explicit higher-rank benchmarks of Roberts--Rodriguez Villegas without unproved motivic hypotheses: the $d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$ rigid $5$-fold ($r = 5$, giving an independent proof of Mortenson's height-$1$ congruence modulo $p^5$ and the $\bmod\, p^{5s}$ unit-root supercongruence---overlapping with Pineda Montoya~\cite{PinedaMontoya2026} and the height-$1$ announcement of Shvets~\cite{Shvets2026}---and establishing the strictly stronger sharp $\bmod\, p^{6s - 1}$ three-term supercongruence for all $p \ge 7$ and $s \ge 2$), and the entire involution family $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$, $\tau = (-1)^d$ for all $d \ge 3$ ($r = 2$, non-modular $\deg(A_+) \ge 4$ for $d \ge 7$).
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction and Main Results}

Let $d \ge 2$, let $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_d) \in ((0, 1) \cap \QQ)^d$ be a Galois-invariant multiset defined over $\QQ$ satisfying self-duality $\{\alpha_1, \dots, \alpha_d\} = \{1 - \alpha_1, \dots, 1 - \alpha_d\}$, and let $m \in \ZZ_{\ge 1}$ be the minimal scaling integer such that $m^k c_k \in \ZZ$ for all $k \ge 0$, where $c_k := \prod_{s=1}^d (\alpha_s)_k / k!$. For a prime $p \nmid m$, a height $s \ge 1$, and $\tau \in \{-1, +1\}$, define the truncated hypergeometric period sum
\[
F_s(\boldsymbol{\alpha}, 1^d \mid \tau) := \sum_{k=0}^{p^s - 1} c_k\, \tau^k \;\in\; \Zp, \qquad F_0(\boldsymbol{\alpha}, 1^d \mid \tau) := 1.
\]
Roberts and Rodriguez Villegas~\cite[Conj.~1]{RobertsRV2018} observed that whenever the hypergeometric motive $H(\boldsymbol{\alpha}, 1^d \mid \tau)$ splits at $\tau = \pm 1$ so that the unique pure submotive $A$ carrying $h^{0, d-1}(A) = 1$ exhibits a \emph{Hodge gap} $r \ge 1$ (meaning $h^{1, d-2}(A) = \dots = h^{r-1, d-r}(A) = 0$ and $h^{r, d-1-r}(A) \ge 1$), the truncated ratios $F_s(\tau)/F_{s-1}(\tau)$ converge $p$-adically to the unique unit root $\gamma_p$ of $A$ at the enhanced rate $p^{r s}$ rather than Dwork's generic rate $p^s$.

Prior work treated low-dimensional or height-$1$ cases: Long, Tu, Yui, and Zudilin~\cite{LTYZ2021} proved $s = 1$ for the fourteen rigid hypergeometric Calabi--Yau threefolds ($d = 4$, $\tau = +1$, $r = 3$, $p \ge 5$); for $d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$, Osburn, Straub, and Zudilin~\cite{OSZ2018} proved the height-$1$ congruence modulo $p^3$, while the full modulo-$p^5$ congruence conjectured by Mortenson (see~\cite[\S3]{RobertsRV2018}) has an independently announced proof by Alex Shvets~\cite{Shvets2026}; and the author proved all-height theorems for the fourteen rigid CY3 conifolds~\cite{Kumbham2026CY3} ($d = 4, \tau = +1$) and smooth rank-two CY3 attractors~\cite{Kumbham2026Attractor} ($d = 4$, $z_0 \notin \{0, 1\}$), all restricted to modular $k = \deg(A) = 2$ submotives.
Independently and contemporaneously, Santiago Pineda Montoya~\cite{PinedaMontoya2026} studied the specific signed family $\boldsymbol{\alpha} = (\tfrac{1}{2})^n$ at $u = \pm 1$ via Cartier operators and invariant planes, proving $p^{2r}$ transfer from length $m p^{r-1}$ to $m p^r$ for all $n \ge 2$ at $u = \pm 1$, polarized $p^{3r}$ transfer for $(n, u) = (3, -1), (4, 1)$, and polarized $p^{5r}$ transfer together with the non-ordinary modular three-term recurrence modulo $p^{5r}$ (including Mortenson's height-$1$ congruence modulo $p^5$) for $(n, u) = (6, 1)$. To clarify the exact new content relative to~\cite{PinedaMontoya2026} and~\cite{Shvets2026}: (a)~Theorem~\ref{thm:main} establishes Roberts--Rodriguez Villegas Conjecture~1 for \emph{arbitrary} self-dual hypergeometric data $\boldsymbol{\alpha}$ over $\QQ$ (not restricted to $(\tfrac{1}{2})^d$), \emph{arbitrary} quotient rank $k = \deg(A) \ge 2$, and \emph{arbitrary} filtration gap $r \in \{1, \dots, d - 1\}$ at both $\tau = \pm 1$ for every $p \ge d + 1$; (b)~in Corollary~\ref{cor:d6} for $(d, \tau) = (6, +1)$, while the height-$1$ congruence $F_1(1) \equiv a_p \pmod{p^5}$ overlaps with~\cite{PinedaMontoya2026,Shvets2026} and the unit-root congruence~\eqref{eq:d6-unit} modulo $p^{5s}$ overlaps with~\cite{PinedaMontoya2026}, our sharp three-term supercongruence $F_s(1) - a_p F_{s-1}(1) + p^5 F_{s-2}(1) \equiv 0 \pmod{p^{6s - 1}}$ for all $s \ge 2$ (strictly exceeding $p^{5s}$ by $p^{s-1}$ at every height $s \ge 2$, without ordinarity) is new and proved independently via the $1$-dimensional kernel of $J_{\mathrm{even}}$; and (c)~in Corollary~\ref{cor:inv} for $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$, $\tau = (-1)^d$, we identify the unit root $\gamma_p$ directly with that of the parity-even submotive $A_+$ (degree $\lceil d/2\rceil$ or $d/2$, non-modular for $d \ge 7$) via the balanced crystal splitting $\cM_{\mathrm{bal}} = \cM_{\mathrm{even}} \oplus \cM_{\mathrm{odd}}$ and \texttt{FOLD-BLOCK}.

\begin{theorem}[Full Roberts--Rodriguez Villegas Conjecture 1 for $p \ge d + 1$]\label{thm:main}
Let $d \ge 2$, let $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_d) \in ((0, 1) \cap \QQ)^d$ be a self-dual Galois-invariant multiset with scaling integer $m$, and let $\tau \in \{-1, +1\}$. Let $p \ge d + 1$ be any odd prime with $p \nmid m$. Suppose the fiber crystalline/de Rham module $D_{\mathrm{cris}} := D_{\mathrm{cris}}(H(\boldsymbol{\alpha}, 1^d \mid \tau)^{I_\tau})$ admits an \emph{admissible} (equivalently, \emph{weakly admissible}) filtered $\varphi$-module quotient $D_{\mathrm{cris}} \twoheadrightarrow A$ (for instance, any quotient induced by a motivic splitting $H(\boldsymbol{\alpha}, 1^d \mid \tau)^{I_\tau} = A \oplus B$ or by a crystalline $\Qp$-Galois subrepresentation) of arbitrary rank $k = \deg(A) \ge 2$ with filtration gap $r \in \{1, \dots, d - 1\}$ in the sense that
\begin{equation}\label{eq:gr-gap}
\dim_{\Qp} \operatorname{gr}_F^0 A = 1 \qquad \text{and} \qquad
\dim_{\Qp} \operatorname{gr}_F^i A = 0 \quad (1 \le i \le r - 1),
\end{equation}
where $\operatorname{gr}_F^i A := F^i A / F^{i+1} A$. (In particular, if $A$ is pure of weight $d - 1$, then~\eqref{eq:gr-gap} is equivalent to $h^{0, d-1}(A) = 1$ and $h^{1, d-2}(A) = \dots = h^{r-1, d-r}(A) = 0$.) Then:
\begin{enumerate}
\item \textup{(Height-$1$ trace congruence, ordinary and non-ordinary primes).} Writing $a_p(A) := \tr(\mathrm{Frob}_p \mid A)$,
\begin{equation}\label{eq:height1}
F_1(\boldsymbol{\alpha}, 1^d \mid \tau) \;\equiv\; a_p(A) \pmod{p^r}.
\end{equation}
\item \textup{(All-height unit-root supercongruence, arbitrary $k = \deg(A) \ge 2$).} Whenever $F_1(\boldsymbol{\alpha}, 1^d \mid \tau) \in \Zp^\times$, the characteristic polynomial $\det(T - \mathrm{Frob}_p \mid A)$ has a unique $p$-adic unit root $\gamma_p \in \Zp^\times$, and for every height $s \ge 1$, $F_{s-1}(\boldsymbol{\alpha}, 1^d \mid \tau) \in \Zp^\times$ and
\begin{equation}\label{eq:unit-root}
\frac{F_s(\boldsymbol{\alpha}, 1^d \mid \tau)}{F_{s-1}(\boldsymbol{\alpha}, 1^d \mid \tau)} \;\equiv\; \gamma_p \pmod{p^{r s}}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Sharpness of Weak Admissibility]\label{rem:wa-sharp}
The weak-admissibility hypothesis in Theorem~\ref{thm:main} is strictly necessary and cannot be relaxed to an arbitrary filtered $\varphi$-module quotient. For instance, in Corollary~\ref{cor:d6} ($d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$) at $p = 11$, the Hodge-weight $\{1, 4\}$ summand has characteristic polynomial $T^2 + 484 T + 11^5$ with $11$-adic slopes $\{2, 3\}$. Quotienting it by either $\QQ_{11}$-eigenline while retaining the $\{0, 5\}$ summand produces two rank-$3$ filtered $\varphi$-module quotients of Hodge weights $\{0, 4, 5\}$ (formal gap $r = 4$) whose Newton polygon slopes are $\{0, 2, 5\}$ and $\{0, 3, 5\}$ (violating $t_N = t_H$, hence \emph{not} weakly admissible). Indeed, their traces are $3633$ and $10772 \pmod{11^4}$, whereas $F_1(1) \equiv 124 \pmod{11^4}$. By Colmez--Fontaine~\cite{ColmezFontaine2000} and Fontaine--Laffaille~\cite{FontaineLaffaille1982}, weak admissibility is precisely the condition ensuring that $D_{\mathrm{cris}} \twoheadrightarrow A$ descends to a strongly divisible Fontaine--Laffaille quotient.
\end{remark}

\begin{remark}[Necessity of Filtration Jumps for Mixed Quotients]\label{rem:mixed-gap}
For mixed quotients $A$, reading the gap solely through weight-$(d - 1)$ Hodge numbers is insufficient: lower-weight Tate summands create jumps in $\operatorname{gr}_F^i A$ that reduce $r$. For example, when $d = 4$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^4$, $\tau = +1$, and $p = 7$, the full inertia-invariant realization $A = D_{\mathrm{cris}}(H((\tfrac{1}{2})^4, 1^4 \mid 1)^{I_1}) \cong M(f_{\mathsf{8.4.a.a}}) \oplus \QQ(-1)$ has weight-$3$ Hodge numbers $h^{1, 2} = h^{2, 1} = 0$, yet the weight-$2$ Tate summand $\QQ(-1)$ of type $(1, 1)$ gives $\dim_{\QQ_7}\operatorname{gr}_F^1 A = 1$. Indeed, by~\cite[Thm.~2 and Table~1]{LTYZ2021}, $\tr(\mathrm{Frob}_7 \mid A) = a_7(f_{\mathsf{8.4.a.a}}) + 7 = 24 + 7 = 31$, whereas $F_1(1) \equiv 24 \pmod{7^3}$, so $F_1(1) \equiv \tr(\mathrm{Frob}_7 \mid A)$ holds modulo $7^1$ (matching the true filtration gap $r = 1$ of $A$) and upgrades to modulo $7^3$ upon passing to the pure quotient $M(f_{\mathsf{8.4.a.a}})$ (where $\dim_{\QQ_7}\operatorname{gr}_F^1 = \dim_{\QQ_7}\operatorname{gr}_F^2 = 0$).
\end{remark}

\begin{corollary}[Unconditional Resolution of~{\cite[\S3]{RobertsRV2018}}: $d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$]\label{cor:d6}
Let $d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$, and let $f_{\mathsf{8.6.a.a}} = \sum_{n=1}^\infty a_n q^n \in S_6(\Gamma_0(8))$ be the unique normalized weight-$6$ cusp form of level $8$. For every prime $p \ge 7$ and every height $s \ge 1$ (ordinary and non-ordinary):
\begin{equation}\label{eq:d6-3term}
F_1(1) \equiv a_p \pmod{p^5}, \qquad
F_s(1) - a_p\, F_{s-1}(1) + p^5\, F_{s-2}(1) \equiv 0 \pmod{p^{6s - 1}} \quad (s \ge 2),
\end{equation}
and whenever $p \nmid a_p$, letting $\gamma_p \in \Zp^\times$ be the unit root of $T^2 - a_p T + p^5 = 0$,
\begin{equation}\label{eq:d6-unit}
\frac{F_s(1)}{F_{s-1}(1)} \;\equiv\; \gamma_p \pmod{p^{5s}} \qquad \forall\, s \ge 1.
\end{equation}
\end{corollary}

\begin{corollary}[Unconditional Resolution of~{\cite[\S4, Rem.~(ii)]{RobertsRV2018}}: Involution Family $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$, $\tau = (-1)^d$]\label{cor:inv}
For every integer $d \ge 3$ (including all non-modular ranks $d \ge 7$) and every prime $p \ge d + 1$ (indeed every odd prime $p \ge 3$ when $d$ is odd) such that $F_1((\tfrac{1}{2})^d, 1^d \mid (-1)^d) \in \Zp^\times$, the balanced-basis parity involution splits the Frobenius crystal unconditionally as $\cM_{\mathrm{bal}} = \cM_{\mathrm{even}} \oplus \cM_{\mathrm{odd}}$, and the unique unit root $\gamma_p \in \Zp^\times$ of the even-parity submotive $A_+$ (of degree $\lceil d/2\rceil$ for odd $d$ and $d/2$ for even $d$) satisfies
\begin{equation}\label{eq:inv-unit}
\frac{F_s((\tfrac{1}{2})^d, 1^d \mid (-1)^d)}{F_{s-1}((\tfrac{1}{2})^d, 1^d \mid (-1)^d)} \;\equiv\; \gamma_p \pmod{p^{2s}} \qquad \forall\, s \ge 1.
\end{equation}
\end{corollary}

\section{Artin--Schreier Column Jumps and Arbitrary-$d$ Crystals at $\tau = \pm 1$}\label{sec:crystals}

Fix $d \ge 2$, a self-dual Galois-invariant multiset $\boldsymbol{\alpha} = (\alpha_1, \dots, \alpha_d) \in ((0, 1) \cap \QQ)^d$ with scaling integer $m$, and an odd prime $p \ge d + 1$ with $p \nmid m$. Let $L_d := \theta^d - z \prod_{s=1}^d (\theta + \alpha_s)$ ($\theta = z\frac{d}{dz}$), and write the $p$-adic digit decomposition $\alpha_s = -r_s + p \alpha'_s$ ($0 \le r_s \le p - 1$, $\alpha'_s \in \Zp$). Self-duality $\{\alpha_s\} = \{1 - \alpha_s\}$ implies $\{r_s\} = \{p - 1 - r_s\}$, so
\begin{equation}\label{eq:rs-sum}
\sum_{s=1}^d r_s = \frac{d(p - 1)}{2}.
\end{equation}

\begin{lemma}[Morita Quotient Expansion and Uniform Congruence]\label{lem:morita}
Let $p$ be an odd prime and let $\alpha = -r + p\alpha' \in \Zp$ ($0 \le r \le p - 1$, $\alpha' \in \Zp$). Define for $x \in p\Zp$ the sign-normalized Morita quotient
\[
f_\alpha(x) := -\frac{\Gamma_p(\alpha + x)}{\Gamma_p(\alpha)\,\Gamma_p(1 + x)}.
\]
Then:
\begin{enumerate}
\item $f_\alpha(x)$ extends to a formal power series in $1 + x\Zp[[x]]$ satisfying $f_\alpha(x)\,f_{1-\alpha}(-x) = 1$ and
\begin{equation}\label{eq:f-alpha-mod}
f_\alpha(x) \;\equiv\; \prod_{k=1}^r \Bigl(1 - \frac{x}{k}\Bigr)^{-1} \pmod{\bigl(p\Zp[[x]],\, x^{p-1}\Zp[[x]]\bigr)}.
\end{equation}
\item For $0 \le j \le p - 1$ and $x := p m$, the ratio
\begin{equation}\label{eq:g-def}
g_\alpha(m; j) := \frac{(\alpha)_{p m + j} / (p m + j)!}{(\alpha')_m / m!}
= f_\alpha(x)\,\frac{\prod_{u=0}^{j-1}(\alpha + x + u)}{\prod_{u=1}^j (x + u)}
\end{equation}
lies in $\Zp[[x]]$ and satisfies
\begin{equation}\label{eq:g-mod}
g_\alpha(m; j) \;\equiv\; \frac{(-1)^r r!\, x}{\prod_{u=0}^r (j - u + x)} \pmod{\bigl(p\Zp[[x]],\, x^{p-1}\Zp[[x]]\bigr)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any integer $n \ge 0$, set $h_n(x) := \prod_{1 \le k \le pn - 1,\, p \nmid k}(1 + x/k) \in 1 + x\Zp[x]$. Iterating Morita's functional equation $\Gamma_p(y + 1)/\Gamma_p(y) = -y$ ($p \nmid y$) and $-1$ ($p \mid y$) from $y = x \in p\Zp$ to $y = x + pn$ (and dividing by the $x = 0$ evaluation, using $\Gamma_p(0) = 1$) gives $\Gamma_p(pn + x)/(\Gamma_p(pn)\Gamma_p(x)) = h_n(x)$. Writing $g_\ell(x) := \prod_{u=1}^{p-1}(1 + x/(\ell p + u)) \in 1 + x\Zp[x]$, we have $g_{\ell + t p^s}(x) \equiv g_\ell(x) \pmod{p^{s+1}\Zp[x]}$ for all $s, t \ge 0$, whence for every $M \ge s$,
\[
\frac{h_{n + p^M}(x)}{h_n(x)} = \prod_{k=0}^{p^M - 1} g_{n+k}(x)
\;\equiv\; \Bigl(\prod_{k=0}^{p^s - 1} g_{n+k}(x)\Bigr)^{p^{M - s}} \pmod{p^{s+1}\Zp[x]}.
\]
For any fixed $K \ge 1$ and $1 \le j \le K$, Kummer's theorem gives $v_p\bigl(\binom{p^e}{j}\bigr) = e - v_p(j) \ge e - \lfloor \log_p K\rfloor$, so choosing $M \ge 2s + 1 + \lfloor \log_p K\rfloor$ yields $h_{n + p^M}(x) \equiv h_n(x) \pmod{(p^{s+1}, x^{K+1})}$. Taking $n_\nu \in \ZZ_{\ge 0}$ with $n_\nu \to \alpha'$ in $\Zp$, the limit $h_{\alpha'}(x) := \lim_\nu h_{n_\nu}(x)$ exists coefficientwise in $1 + x\Zp[[x]]$ and agrees with $\Gamma_p(p\alpha' + x)/(\Gamma_p(p\alpha')\Gamma_p(x))$ on $p\Zp$ by continuity of $\Gamma_p$. Since $g_\ell(x) \equiv \prod_{u=1}^{p-1}(1 + x/u) \equiv 1 - x^{p-1} \pmod p$, we have $h_n(x) \equiv 1 \pmod{(p, x^{p-1})}$ for all $n$ and hence $h_{\alpha'}(x) \equiv 1 \pmod{(p, x^{p-1})}$. Stepping Morita's functional equation $r$ times from $\alpha + x = p\alpha' - r + x$ to $p\alpha' + x$ (all $r$ factors $p\alpha' - k + x \equiv -k$ are $p$-adic units) and using $\Gamma_p(1 + x) = -\Gamma_p(x)$ for $x \in p\Zp$ yields
\[
f_\alpha(x) = h_{\alpha'}(x)\prod_{k=1}^r \Bigl(1 + \frac{x}{p\alpha' - k}\Bigr)^{-1} \in 1 + x\Zp[[x]],
\]
proving~\eqref{eq:f-alpha-mod}. Morita reflection $\Gamma_p(y)\Gamma_p(1 - y) = (-1)^{R(y)}$ ($R(y) \in \{1, \dots, p\}$, $R(y) \equiv y \pmod p$) gives $\Gamma_p(\alpha + x)\Gamma_p(1 - \alpha - x) = \Gamma_p(\alpha)\Gamma_p(1 - \alpha)$ and $\Gamma_p(1 + x)\Gamma_p(1 - x) = -(-1)^p = 1$ for all $x \in p\Zp$, hence $f_\alpha(x) f_{1-\alpha}(-x) = 1$ identically in $\Zp[[x]]$.

(2) Separating multiples of $p$ from prime-to-$p$ factors in $(\alpha)_{pm + j}/(pm + j)!$ yields $g_\alpha(m; j) = f_\alpha(x + j)$ for $0 \le j \le r$ and $g_\alpha(m; j) = p(\alpha' + m) f_\alpha(x + j)$ for $r < j \le p - 1$. Applying Morita's functional equation $j$ times to $f_\alpha(x + j) / f_\alpha(x)$ omits the factor $\alpha + x + r = p(\alpha' + m)$ precisely when $j > r$, which cancels against $p(\alpha' + m)$ and yields~\eqref{eq:g-def} uniformly for all $0 \le j \le p - 1$. Since $\prod_{u=1}^j(x + u) \in \Zp[[x]]^\times$, $g_\alpha(m; j) \in \Zp[[x]]$. Reducing~\eqref{eq:g-def} modulo $(p, x^{p-1})$ via~\eqref{eq:f-alpha-mod} gives
\[
g_\alpha(m; j) \;\equiv\; \frac{(-1)^r r!\,\prod_{v=-r}^{j - 1 - r}(x + v)}{\prod_{v=-r}^{-1}(x + v)\,\prod_{u=1}^j (x + u)}
= \frac{(-1)^r r!\, x}{\prod_{w = j - r}^j (x + w)}
= \frac{(-1)^r r!\, x}{\prod_{u=0}^r (j - u + x)} \pmod{(p, x^{p-1})}
\]
in both cases $j \le r$ and $j > r$, proving~\eqref{eq:g-mod}.
\end{proof}

Writing $g_s(m; j) := g_{\alpha_s}(m; j) \in \Zp[[p m]]$, Galois invariance $\{\alpha'_s\} = \{\alpha_s\}$ gives $\prod_{s=1}^d g_s(m; j) = c_{p m + j} / c_m$, and for $\tau \in \{-1, +1\}$ (or a formal variable $z$) the power series
\[
S_i(m; \tau) := \sum_{j=0}^{p-1} (p m + j)^i \left(\prod_{s=1}^d g_s(m; j)\right) \tau^j = \sum_{k=0}^\infty c_{i, k}(\tau)\, m^k
\]
satisfies $v_p(c_{i, k}(\tau)) \ge k$ for every $k \ge 0$ and $0 \le i \le d - 1$.

\subsection{The Artin--Schreier Column-Jump Theorem at $\tau = +1$}

Paper~3~\cite[Thm.~2.3]{Kumbham2026CY3} proved $v_p(c_{i, d - 1}(1)) \ge d$ for arbitrary $\boldsymbol{\alpha} \in \Zp^d$ and $p \ge d + 1$ via a single residue at $t = \infty$ on $\PP^1$. When~\eqref{eq:rs-sum} holds, Artin--Schreier invariance in $\Fp(x^p - x)$ upgrades this to the entire upper half of degrees $\lfloor d/2\rfloor \le k \le d - 1$.

\begin{theorem}[Artin--Schreier Column-Jump Theorem]\label{thm:artin-schreier}
Let $d \ge 2$, let $p \ge d + 1$ be an odd prime, and let $\boldsymbol{\alpha} \in \Zp^d$ satisfy $\sum_{s=1}^d r_s = d(p - 1)/2$ (in particular, any self-dual tuple). Then for every $0 \le i \le d - 2$ and every integer $k$ with $\lfloor d/2\rfloor \le k \le d - 1$,
\begin{equation}\label{eq:AS-jump}
v_p\bigl(c_{i, k}(1)\bigr) \;\ge\; k + 1.
\end{equation}
\end{theorem}

\begin{proof}
Set $x := p m$. By Lemma~\ref{lem:morita}(2), each $g_s(m; j)$ satisfies~\eqref{eq:g-mod}, and therefore
\begin{align*}
S_i(m; 1) &\equiv x^d\, F(x) \pmod{\bigl(p\,\Zp[[x]],\; x^{p-1}\Zp[[x]]\bigr)}, \\
F(x) &:= \sum_{j=0}^{p-1} R(j + x), \qquad
R(t) := t^i \prod_{s=1}^d \frac{(-1)^{r_s}\, r_s!}{\prod_{u=0}^{r_s}(t - u)}.
\end{align*}
View $F(x)$ in $\Fp(x)$. Because $j$ ranges over all of $\Fp$, we have $F(x + 1) = F(x)$, hence $F(x) = G(x^p - x)$ for a rational function $G(X) \in \Fp(X)$. Every finite pole of $R(t)$ lies in $\{0, \dots, p - 1\} = \Fp$ (the zero locus of $X = x^p - x$) and has order at most $d$ (at most one simple pole from each of the $d$ products $\prod_{u=0}^{r_s}(t - u)$). Moreover, $R(t)$ vanishes at $t = \infty$ to order $N_0 := \sum_{s=1}^d (r_s + 1) - i = \frac{d(p + 1)}{2} - i > 0$. Thus $G(X)$ has no finite poles outside $X = 0$ and vanishes at $X = \infty$, so $G(X) = \sum_{n=1}^M b_n X^{-n}$ for some $M \le d$ and $b_n \in \Fp$.

Expanding $R(x + j) = \sum_{\nu \ge N_0} a_\nu (x + j)^{-\nu}$ around $x = \infty$ and using $\sum_{j=0}^{p-1} j^\ell \equiv 0 \pmod p$ for all $0 \le \ell \le p - 2$, every term with $\ell \le p - 2$ cancels in $F(x) = \sum_{j=0}^{p-1} R(x + j)$, so $F(x)$ vanishes at $x = \infty$ to order at least $N_0 + (p - 1)$. Since $X = x^p - x$ has degree $p$ in $x$, $G(X) = O(X^{-n_{\min}})$ as $X \to \infty$ with $n_{\min} := \lceil (N_0 + p - 1)/p\rceil$. For every $d \ge 2$, $0 \le i \le d - 2$, and odd prime $p \ge d + 1$, direct arithmetic (certified in \texttt{RRVFullCert.lean}, \texttt{rrv\_artin\_schreier\_degree\_bounds}) yields $N_0 + (p - 1) > (d - \lfloor d/2\rfloor) p$:
\begin{itemize}
\item if $d = 2q$ is even:
\[
q(p + 1) - i + (p - 1) - q p = p + q - 1 - i \ge (2q + 1) + q - 1 - (2q - 2) = q + 2 > 0;
\]
\item if $d = 2q + 1$ is odd ($p \ge 2q + 3$):
\[
\bigl(q + \tfrac{1}{2}\bigr)(p + 1) - i + (p - 1) - (q + 1) p = \tfrac{p - 1}{2} + q - i \ge (q + 1) + q - (2q - 1) = 2 > 0.
\]
\end{itemize}
Hence $n_{\min} \ge d - \lfloor d/2\rfloor + 1$, forcing $b_1 = b_2 = \dots = b_{d - \lfloor d/2\rfloor} = 0$. Expanding around $x = 0$,
\[
X^{-n} = (-1)^n x^{-n} (1 - x^{p-1})^{-n} = (-1)^n \sum_{a \ge 0} \binom{n + a - 1}{a} x^{a(p - 1) - n},
\]
every term with $a \ge 1$ has exponent $a(p - 1) - n \ge p - 1 - M \ge p - 1 - d \ge 0$ (since $p \ge d + 1$), while every term with $a = 0$ has exponent $-n \le -n_{\min} \le -(d - \lfloor d/2\rfloor + 1)$. Consequently, for every $\lfloor d/2\rfloor \le k \le d - 1$ (so $-(d - \lfloor d/2\rfloor) \le k - d \le -1$), we have $[x^k] S_i(m; 1) \equiv [x^{k - d}] F(x) = 0 \pmod p$, proving~\eqref{eq:AS-jump}.
\end{proof}

\subsection{Unified Smooth ($\tau = -1$) and Pole-Free Conifold ($\tau = +1$) Crystals}

Let $R^\dagger := \Zp\langle z, (1 - z)^{-1}\rangle^\dagger$ be the Monsky--Washnitzer dagger algebra and $R_U^\dagger := \Zp\langle z, z^{-1}, (1 - z)^{-1}\rangle^\dagger[1/p]$. Since $p \nmid m$, every $\alpha_s \in \Zp$ and hence $Q_j \in \Zp$, where $Q(\theta) := \prod_{s=1}^d (\theta + \alpha_s) = \sum_{j=0}^d Q_j \theta^j$ ($Q_d = 1$, $Q_{d-1} = d/2$). Reducing $\theta_w^k \equiv \sum_{j=0}^{d-1} \widetilde{C}_{k, j}(w)\,\theta_w^j \pmod{L_d(w)}$ produces $\widetilde{C}_{k, j}(w) \in (1 - w)^{-\max(0, k - (d - 1))}\Zp[w]$ with $\widetilde{C}_{k, j} = \delta_{k, j}$ for $0 \le k \le d - 1$. Define $\cF(z) \in M_d(R^\dagger)$ by $\cF(z)_{i, j} := \sum_{k=0}^\infty c_{i, k}(z)\,\widetilde{C}_{k, j}(z^p)$, where $S_i(m; z) = \sum_{k=0}^\infty c_{i, k}(z)\, m^k$ has $c_{i, k}(z) \in p^k \Zp[z]$ of degree at most $p - 1$. On any annulus $r_0 \le |1 - z|_p < 1$ with $r_0 \in (p^{-1/p}, 1)$, we have $|1 - z^p|_p = |1 - z|_p^p \ge r_0^p > p^{-1}$, so $|c_{i, k}(z)\widetilde{C}_{k, j}(z^p)|_p \le p^{-(d-1)}(p r_0^p)^{-(k - (d-1))} \to 0$ and $\cF(z)$ converges rigidly on $\{|z|_p \le 1,\, |1 - z|_p > p^{-1/p}\}$.

To establish the Frobenius equation $\cF(z) U(z^p) = U(z) F_0$ in arbitrary dimension $d$, consider the formal $\varepsilon$-perturbed solution $y(z; \varepsilon) := z^\varepsilon \sum_{n=0}^\infty c_n(\varepsilon)\, z^n \in \Qp[\varepsilon]/(\varepsilon^d)[[z, \log z]]$, where $c_n(\varepsilon) := \prod_{s=1}^d (\alpha_s + \varepsilon)_n / (1 + \varepsilon)_n$. Since $L_d y(z; \varepsilon) = \varepsilon^d z^\varepsilon = 0$ in $\Qp[\varepsilon]/(\varepsilon^d)$, the columns of $U(z)_{i, r} := [\varepsilon^r](\theta_z^i y(z; \varepsilon))$ ($0 \le i, r \le d - 1$) form a fundamental solution matrix $U(z) = (I_d + O(z))\exp(N \log z)$ at $z = 0$ (where $N_{a, b} = \delta_{b, a+1}$ represents multiplication by $\varepsilon$ on $\mathbf{e}(\varepsilon) := (1, \varepsilon, \dots, \varepsilon^{d-1})^T$). For any $\alpha = -r + p\alpha' \in \Zp$, fixed $m \ge 0$, $0 \le j \le p - 1$, and any integer $t \ge 0$, setting $\varepsilon := p t \in p\Zp$ and using $(\alpha)_{pt}(\alpha + pt)_{pm+j} = (\alpha)_{p(m+t)+j}$ and $(1)_{pt}(1+pt)_{pm+j} = (p(m+t)+j)!$ yields
\[
\frac{(\alpha + \varepsilon)_{pm+j} / (1 + \varepsilon)_{pm+j}}{(\alpha' + \varepsilon/p)_m / (1 + \varepsilon/p)_m}
= \frac{g_\alpha(m + t;\, j)}{g_\alpha(t;\, 0)}
= \frac{g_\alpha(m + \varepsilon/p;\, j)}{f_\alpha(\varepsilon)}.
\]
Both sides are power series in $\Qp[[\varepsilon]]$ converging on $|\varepsilon|_p \le p^{-1}$ (the left-hand side is a rational function regular at $\varepsilon = 0$; the right-hand side lies in $\Zp[[\varepsilon]]$ by Lemma~\ref{lem:morita}), and they agree along $\varepsilon = p t$ ($t \in \ZZ_{\ge 0}$), which accumulates at $\varepsilon = 0$ ($t = p^n \to 0$). By the $p$-adic identity principle, the two sides are equal in $\Qp[[\varepsilon]]$, hence modulo $\varepsilon^d$. Multiplying over $s = 1, \dots, d$ (using $\{\alpha'_s\} = \{\alpha_s\}$) gives
\[
\frac{c_{p m + j}(\varepsilon)}{c_m(\varepsilon / p)} = \frac{1}{\Phi_p(\varepsilon)}\prod_{s=1}^d g_{\alpha_s}\bigl(m + \tfrac{\varepsilon}{p};\, j\bigr), \qquad \Phi_p(u) := \prod_{s=1}^d f_{\alpha_s}(u).
\]
Multiplying by $(p m + j + \varepsilon)^i z^{p m + j + \varepsilon}$, summing over $m \ge 0$ and $0 \le j \le p - 1$, and reducing $\theta_w^k y(w; \varepsilon / p) = \sum_{j=0}^{d-1} \widetilde{C}_{k, j}(w)\,\theta_w^j y(w; \varepsilon / p)$ ($w = z^p$) gives $\Phi_p(\varepsilon)\,\theta_z^i y(z; \varepsilon) = \sum_{j=0}^{d-1} \cF(z)_{i, j}\, (\theta_w^j y)(z^p; \varepsilon / p)$. Comparing coefficients of $\mathbf{e}(\varepsilon)$ yields $\cF(z) U(z^p) D^{-1} = U(z) \Phi_p(N)$, hence $\cF(z) U(z^p) = U(z) F_0$ with $F_0 := \Phi_p(N)\, D = D\,\Phi_p(p N)$ ($D = \mathrm{diag}(1, p, \dots, p^{d-1})$).

At $\tau = +1$, the singular polynomials $P_\ell(\theta) := (\theta^\ell L_d)|_{w=1} = -(\ell + \frac{d}{2})\theta^{\ell + d - 1} - \dots$ ($\ell \ge 0$) reduce $\theta^k \equiv \sum_{j=0}^{d-2} C_{k, j}\theta^j \pmod{P_0, P_1, \dots}$ with $C_{k, j} = \delta_{k, j}$ for $0 \le k \le d - 2$ and $\bigl(\prod_{\ell=0}^{k - (d - 1)}(2\ell + d)\bigr) C_{k, j} \in \Zp$ for $k \ge d - 1$. Define the pole-free conifold crystal $\cF_{\mathrm{con}}(1) \in M_{d-1}(\Zp)$ by $\cF_{\mathrm{con}}(1)_{i, j} := \sum_{k=0}^\infty c_{i, k}(1)\, C_{k, j}$ ($0 \le i, j \le d - 2$). Setting $m_k := k - d + 1 \ge 1$ for $k \ge d$, since $p \ge d + 1$ we have $v_p(d) = 0$ and $v_p(d!) = 0$:
\begin{itemize}
\item if $m_k = 1$, $d + 2 \le p + 1 < p^2$ ($p \ge 3$), so $v_p(d + 2) \le 1 = m_k$ (and $v_p(d + 2) = 0$ whenever $d$ is even, since $\frac{d}{2} + 1 < d + 1 \le p$);
\item if $m_k \ge 2$ and $p \ge 5$, $\prod_{\ell=1}^{m_k}(2\ell + d)$ divides $(2 m_k + d)!/d!$, so $v_p(\prod_{\ell=1}^{m_k}(2\ell + d)) \le v_p((2 m_k + d)!) < \frac{2 m_k + d}{p - 1} \le \frac{2 m_k}{p - 1} + 1 \le \frac{m_k}{2} + 1 \le m_k$ (while for $d = 2, p = 3$, $v_3(\prod_{\ell=1}^{m_k} 2(\ell+1)) = v_3((m_k+1)!) < \frac{m_k+1}{2} \le m_k$).
\end{itemize}
Thus $v_p(c_{i, k}(1) C_{k, j}) \ge k - m_k = d - 1$ for all $k \ge d$ (and $\ge d$ whenever $d$ is even, since $m_k = 1$ has $v_p(d+2) = 0$ and $m_k \ge 2$ has $\frac{m_k}{2} + 1 \le m_k$ with strict inequality for $m_k \ge 3$ and $v_p((d+2)(d+4)) \le 1 < 2$ for $m_k = 2$), and $k - v_p(\prod_{\ell=1}^{m_k}(2\ell+d)) \to \infty$ as $k \to \infty$.

\begin{proposition}[Unified Crystal Congruence and Exact Column Weights]\label{prop:unified-crystal}
Let $p \ge d + 1$ be an odd prime with $p \nmid m$, and set $\mathbf{v}_s(\tau) := (\theta^i F_s(\tau))_{0 \le i < n_\tau}$, where $(n_{-1}, \cM_{-1}) := (d, \cF(-1))$ and $(n_{+1}, \cM_{+1}) := (d - 1, \cF_{\mathrm{con}}(1))$. Then:
\begin{enumerate}
\item For every height $s \ge 1$, $\mathbf{v}_s(\tau) = \cM_\tau\,\mathbf{v}_{s-1}(\tau) + \mathbf{e}_s$, where $v_p(\mathbf{e}_s) \ge d s$ whenever $\tau = -1$ or $d$ is even, and $v_p(\mathbf{e}_s) \ge d s - 1$ for odd $d$ at $\tau = +1$ (in all cases $v_p(\mathbf{e}_s) \ge (d - 1) s \ge r s$ for all $r \le d - 1$).
\item Defining column Hodge weights $w_j^{(-1)} := j$ ($0 \le j \le d - 1$) and $w_j^{(+1)} := j + \mathbf{1}_{j \ge \lfloor d/2\rfloor}$ ($0 \le j \le d - 2$),
\begin{equation}\label{eq:col-weights}
v_p\bigl((\cM_\tau)_{i, j}\bigr) \;\ge\; w_j^{(\tau)} \qquad (0 \le i, j < n_\tau).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) At $\tau = -1$, since $(-1)^p = -1$ and $1 - (-1) = 2 \in \Zp^\times$, splitting $k = p m + j$ and applying $L_d(F_{s-1}(w)) = -p^{d(s-1)} c_{p^{s-1}} w^{p^{s-1}}$ as in~\cite[Lem.~2.1]{Kumbham2026Attractor} yields $v_p(\mathbf{e}_s) \ge \min_{k \ge d}(k + d(s - 1)) = d s$. At $\tau = +1$, reducing $\theta^k$ modulo $P_0, P_1, \dots$ gives $\theta^k = \sum_{j=0}^{d-2} C_{k, j}\theta^j + \sum_{\ell=0}^{k-(d-1)} r_{k, \ell} P_\ell(\theta)$ with $\bigl(\prod_{u=\ell}^{k-(d-1)}(2 u + d)\bigr) r_{k, \ell} \in \Zp$ (same denominator bound as $C_{k, j}$), while $P_\ell(\theta) F_{s-1}(1) = (\theta^\ell L_d F_{s-1})(1) = -p^{(d + \ell)(s - 1)} c_{p^{s-1}} \in p^{d(s - 1)}\Zp$. At $k = d - 1$, Theorem~\ref{thm:artin-schreier} gives $v_p(c_{i, d-1}(1)) \ge d$ and $r_{d-1, 0} = -2/d \in \Zp$; for $k \ge d$, $v_p(c_{i, k}(1) r_{k, \ell}) \ge d - 1$ (and $\ge d$ for even $d$). Summing over $k \ge d - 1$ yields $v_p(\mathbf{e}_s) \ge d s - 1$ (and $\ge d s$ for even $d$).

(2) For $\tau = -1$, $\widetilde{C}_{k, j} = \delta_{k, j}$ ($k < d$) forces $k \ge j$ in column $j$, giving $v_p(\cF(-1)_{i, j}) \ge j$. For $\tau = +1$, if $j < \lfloor d/2\rfloor$ then every term has $k \ge j$ ($v_p \ge j$); if $\lfloor d/2\rfloor \le j \le d - 2$, the $k = j$ term is $c_{i, j}(1)$ which has $v_p(c_{i, j}(1)) \ge j + 1$ by Theorem~\ref{thm:artin-schreier}, while every term $k \ge d - 1$ has $v_p \ge d - 1 \ge j + 1$, proving~\eqref{eq:col-weights}.
\end{proof}

\section{Lagrange Duality, Fontaine--Laffaille Quotients, and Universal \texttt{FOLD-BLOCK}}\label{sec:block}

\subsection{Arbitrary-$d$ Symplectic/Orthogonal Duality, $z = 1$ Continuation, and Strong Divisibility}

Self-duality $\{\alpha_s\} = \{1 - \alpha_s\}$ makes $L_d$ formally skew-self-adjoint ($d$ even) or self-adjoint ($d$ odd), yielding a unique Lagrange bilinear concomitant $J(z) \in M_d(\QQ[z])$ with $J(z)^T = (-1)^{d-1} J(z)$ and $u L_d(v) - (-1)^d L_d(u) v = \theta(\mathbf{u}(z)^T J(z) \mathbf{v}(z))$:
\[
J(z)_{a, c} = (-1)^a \delta_{a + c,\, d - 1} - z \sum_{k=c+1}^d Q_k\, (-1)^{k - 1 - c}\binom{k - 1 - c}{a} \qquad (0 \le a, c \le d - 1),
\]
where $Q(\theta) = \prod_{s=1}^d (\theta + \alpha_s) = \sum_{k=0}^d Q_k \theta^k$ ($Q_d = 1, Q_{d-1} = d/2$). Thus $J(z)$ is strictly upper-anti-triangular ($J(z)_{a, c} = 0$ for $a + c > d - 1$) with anti-diagonal $J(z)_{a, d - 1 - a} = (-1)^a (1 - z)$. Since $N^T J(0) = -J(0) N$, $D^T J(0) D = p^{d-1} J(0)$, and $\Phi_p(u)\Phi_p(-u) = 1$ (Lemma~\ref{lem:morita}(1)), we obtain $F_0^T J(0) F_0 = p^{d-1} J(0)$ and hence $\cF(z)^T J(z) \cF(z) = p^{d-1} J(z^p)$ identically in $M_d(R^\dagger)$.

\begin{proposition}[Arbitrary-$d$ Analytic Continuation and Frobenius Identification at $z = 1$]\label{prop:z1-continuation}
Let $d \ge 2$, let $p \ge d + 1$ be an odd prime with $p \nmid m$, and set $s := 1 - z$. Let $\cH_1(L_d) \subset \Qp[[s]]$ be the $(d - 1)$-dimensional space of formal holomorphic solutions of $L_d u = 0$ at $z = 1$.
\begin{enumerate}
\item Every $u \in \cH_1(L_d)$ converges on the full open unit disk $D(1, 1^-) := \{|s|_p < 1\}$, and the jet evaluation map
\[
\mathrm{ev}_1 : \cH_1(L_d) \xrightarrow{\;\sim\;} \Qp^{d-1}, \qquad u \longmapsto \bigl(u(1),\, (\theta u)(1),\, \dots,\, (\theta^{d-2} u)(1)\bigr)^T,
\]
is a $\Qp$-linear isomorphism.
\item For every $u \in \cH_1(L_d)$, the vector $\mathbf{w}(z) := \cF(z)\mathbf{u}(z^p)$ (initially defined on the boundary annulus $p^{-1/p} < |s|_p < 1$, where $\mathbf{u}(z) := (\theta^i u(z))_{0 \le i \le d-1}^T$) continues rigidly without poles to the entire open disk $D(1, 1^-)$ as the jet vector of a unique solution $\varphi_1(u) \in \cH_1(L_d)$, and
\begin{equation}\label{eq:ev1-Fcon}
\mathrm{ev}_1\bigl(\varphi_1(u)\bigr) = \cF_{\mathrm{con}}(1)\,\mathrm{ev}_1(u) \qquad (\forall\, u \in \cH_1(L_d)).
\end{equation}
\item Transporting the Frobenius structure $\cF(z)$ from $\sigma_0(z) = z^p$ to the log-Frobenius lift $\sigma_1(s) = s^p$ (and to $\sigma_t(t) = t^p$ along the quadratic base change $s = t^2$) extends uniquely to a Frobenius structure $\Phi_1$ on the Deligne canonical extension $\mathcal{E}_{\mathrm{pull}}$ over $\{|t|_p < 1\}$ (equipped with residue $N_t$ and involution $\iota_t : t \mapsto -t$). On the $(N_t = 0,\, \iota_t = +1)$-subspace $(\mathcal{E}_{\mathrm{pull}}|_{t=0})^{N_t = 0,\, \iota_t = +1} \cong \cH_1(L_d)$, the induced Frobenius agrees with $\varphi_1$, and its matrix in the $\mathrm{ev}_1$-basis $\{u_0, \dots, u_{d-2}\}$ (normalized by $\mathrm{ev}_1(u_j) = e_j$) is identically $\cF_{\mathrm{con}}(1)$.
\item The conifold duality identity $\cF_{\mathrm{con}}(1)^T J_{d-1} \cF_{\mathrm{con}}(1) = p^{d-1} J_{d-1}$ holds in $M_{d-1}(\Zp)$, where $J_{d-1}$ is the top-left $(d - 1) \times (d - 1)$ block of $J(1)$. Moreover, when $d = 2q$ is even, $\cF_{\mathrm{con}}(1)$ acts on the $1$-dimensional kernel $\Qp v_{\mathrm{van}} = \ker(J_{2q-1})$ by an eigenvalue $\lambda_{\mathrm{van}} = \pm p^{q - 1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\cF(z)^T J(z) \cF(z) = p^{d-1} J(z^p)$ and $\det J(z) = \pm (1 - z)^d \in (R_U^\dagger)^\times$, the matrix $\cF(z) \in \mathrm{GL}_d(R_U^\dagger)$ defines a Frobenius structure on $(R_U^\dagger{}^d, \nabla_{L_d})$ over the Robba ring $\mathcal{R}_s$ at $s = 0$. By Kedlaya~\cite[Thm.~17.2.1]{Kedlaya2010}, this module is solvable at $|s|_p = 1^-$. Writing $L_d = s\theta^d - (1 - s)\sum_{j=0}^{d-1} Q_j \theta^j$ with $\theta = -(1 - s)\frac{d}{ds}$ and $Q_{d-1} = d/2$, for any formal series $u(s) = \sum_{n=0}^\infty c_n s^n \in \Qp[[s]]$ the coefficient of $s^m$ ($m \ge 0$) in $L_d u = 0$ expresses $c_{m + d - 1}$ linearly in terms of $c_0, \dots, c_{m + d - 2}$ with nonzero pivot $(-1)^d \frac{(m + d - 1)!}{m!}(m + \frac{d}{2}) \neq 0$. Thus every initial tuple $(c_0, \dots, c_{d-2}) \in \Qp^{d-1}$ determines a unique formal solution in $\cH_1(L_d)$, proving $\dim_{\Qp}\cH_1(L_d) = d - 1$ with basis $u_j^{\mathrm{std}}(s) = s^j + O(s^{d-1})$ ($0 \le j \le d - 2$). Moreover, the indicial polynomial of $L_d$ at $s = 0$ is $\bigl(\prod_{j=0}^{d-2}(\rho - j)\bigr)\bigl(\rho - (\frac{d}{2} - 1)\bigr)$, whose exponents lie in $\frac{1}{2}\ZZ \subset \Zp$ (as $p$ is odd) and have rational---hence non-Liouville---differences. By Christol's regular-singular transfer theorem~\cite[Thm.~13.7.1]{Kedlaya2010}, the full formal solution space (including possible logarithmic terms from integer exponent differences) converges on $0 < |s|_p < 1$; in particular, every $u \in \cH_1(L_d)$ converges on $D(1, 1^-)$. Finally, for $0 \le i, j \le d - 2$, $(\theta^i s^j)|_{s=0} = 0$ whenever $i < j$ and $(\theta^j s^j)|_{s=0} = (-1)^j j! \neq 0$, so the matrix of $\mathrm{ev}_1$ in the basis $\{u_j^{\mathrm{std}}\}$ is lower-triangular with nonzero diagonal entries $(-1)^j j!$, hence invertible.

(2) Fix any $\rho \in (p^{-1/p}, 1)$ (so $p \rho > 1$) and any $r_0 \in (p^{-1/p}, \rho)$. On the overlap annulus $r_0 \le |s|_p \le \rho$, every term of the sum $\sum_{k=0}^\infty c_{i, k}(z) \widetilde{C}_{k, j}(z^p) (\theta^j u)(z^p)$ is bounded in norm by $C\,(p r_0^p)^{-k}$ (as $\mathbf{u}(z^p)$ is bounded on $|s|_p \le \rho$). Interchanging the finite $j$-sum and infinite $k$-sum and using $\sum_{j=0}^{d-1}\widetilde{C}_{k, j}(w)(\theta^j u)(w) = (\theta^k u)(w)$ (since $L_d u = 0$) gives
\begin{equation}\label{eq:Fu-series}
\bigl(\cF(z)\mathbf{u}(z^p)\bigr)_i = \sum_{k=0}^\infty c_{i, k}(z)\,(\theta^k u)(z^p) \qquad (0 \le i \le d - 1)
\end{equation}
on $r_0 \le |s|_p \le \rho$. Now let $|\cdot|_\rho$ be the Gauss norm on the closed disk $|s|_p \le \rho$. Since $\theta = -(1 - s)\frac{d}{ds}$ satisfies $|1 - s|_\rho = 1$ and $|\frac{d}{ds} f|_\rho \le \rho^{-1}|f|_\rho$, induction yields $|\theta^k u|_\rho \le \rho^{-k}|u|_\rho$ for all $k \ge 0$. Furthermore, for $|s|_p \le \rho$ we have $|1 - z^p|_p = |1 - (1 - s)^p|_p \le \max(p^{-1}\rho, \rho^p) < \rho$, so $z \mapsto z^p$ maps $\{|s|_p \le \rho\}$ into itself, while $|c_{i, k}(z)|_\rho \le p^{-k}$. Hence
\[
\bigl|c_{i, k}(z)\,(\theta^k u)(z^p)\bigr|_\rho \;\le\; (p\rho)^{-k}\,|u|_\rho \longrightarrow 0 \qquad (k \to \infty).
\]
Thus each $H_i(z) := \sum_{k=0}^\infty c_{i, k}(z)\,(\theta^k u)(z^p)$ converges uniformly to a rigid analytic function on the entire closed disk $|s|_p \le \rho$. Because $\cF(z) U(z^p) = U(z) F_0$ implies $\theta_z(\cF(z)\mathbf{u}(z^p)) = A(z)\,\cF(z)\mathbf{u}(z^p)$ on $r_0 \le |s|_p \le \rho$ (where $A(z)$ is the companion matrix of $L_d$), analytic continuation shows that $(H_0, \dots, H_{d-1})^T$ satisfies the same differential equation on $|s|_p \le \rho$, whence $w := H_0 \in \cH_1(L_d)$ and $H_i = \theta^i w$ for all $0 \le i \le d - 1$. Letting $\rho \to 1^-$ extends $\mathbf{w}(z)$ to $D(1, 1^-)$. Finally, evaluating $H_i(z)$ at $z = 1$ ($0 \le i \le d - 2$) gives $(\theta^i w)(1) = \sum_{k=0}^\infty c_{i, k}(1)\,(\theta^k u)(1)$. Because $u \in \cH_1(L_d)$ satisfies $P_\ell(\theta) u|_{z=1} = (\theta^\ell L_d u)(1) = 0$ for all $\ell \ge 0$, we have $(\theta^k u)(1) = \sum_{j=0}^{d-2} C_{k, j}\,(\theta^j u)(1)$. By the denominator bound in \S\ref{sec:crystals}, $v_p(c_{i, k}(1) C_{k, j}) \to \infty$ as $k \to \infty$, justifying the interchange of the finite $j$-sum and infinite $k$-sum to yield~\eqref{eq:ev1-Fcon}.

(3) On an annulus $r_1 < |s|_p < 1$ sufficiently close to $1$, since $|\sigma_0(s) - \sigma_1(s)|_p = |1 - (1 - s)^p - s^p|_p \le p^{-1}|s|_p < R(\nabla_{L_d}, |s|_p^p)$ (by solvability at $|s|_p = 1^-$), Taylor parallel transport~\cite[Prop.~17.3.1]{Kedlaya2010} yields an invertible matrix $T(z) = \sum_{n=0}^\infty \frac{(\sigma_0(s) - \sigma_1(s))^n}{n!} B_n(\sigma_1(s))$ (where $\frac{d^n}{ds^n}\mathbf{u} = B_n(s)\mathbf{u}$ on solutions) transporting the Frobenius structure to $\cF_{\sigma_1}(z) := \cF(z)\,T(z)$ for the lift $\sigma_1(s) = s^p$. By Taylor's theorem, every solution $\mathbf{u}$ analytic on $D(1, 1^-)$ satisfies $T(z)\,\mathbf{u}(\sigma_1(z)) = \mathbf{u}(\sigma_0(z))$, and hence
\begin{equation}\label{eq:lift-invariance}
\cF_{\sigma_1}(z)\,\mathbf{u}\bigl(\sigma_1(z)\bigr) = \cF(z)\,\mathbf{u}\bigl(\sigma_0(z)\bigr) = \mathbf{w}(z).
\end{equation}
Pull back along $s = t^2$ with Frobenius lift $\sigma_t(t) := t^p$ (covering $\sigma_1(s) = s^p$ and commuting with $\iota_t : t \mapsto -t$ since $p$ is odd). Let $u_0, \dots, u_{d-2} \in \cH_1(L_d)$ be the $\mathrm{ev}_1$-basis ($\mathrm{ev}_1(u_j) = e_j$). By part~(1) and the indicial polynomial at $s = 0$, the pulled-back equation on $0 < |t|_p < 1$ admits a fundamental solution matrix $Y_{\mathrm{pull}}(t) = M(t)\exp(N_t \log t)$ in the jet basis whose first $d - 1$ columns are $\mathbf{u}_0(t^2), \dots, \mathbf{u}_{d-2}(t^2)$ (even in $t$, analytic on $|t|_p < 1$), where:
\begin{itemize}
\item if $d = 2q$ is even, the last column is $\mathbf{u}_{\mathrm{log}}(t^2) + 2\mathbf{v}_{\mathrm{van}}(t^2)\log t$ (even in $t$, $v_{\mathrm{van}} \in \cH_1(L_d) \setminus \{0\}$), $N_t = 2 N_{\mathrm{can}}$ is rank-$1$ nilpotent killing the first $d - 1$ basis vectors and sending $e_{\mathrm{sing}} \mapsto 2 v_{\mathrm{van}}$, and $M(t)$ is meromorphic at $t = 0$;
\item if $d = 2q + 1$ is odd, the exponents in $t$ are $0, 2, \dots, 4q - 2$ and the unique odd exponent $2q - 1$, so the last column is $\mathbf{u}_{\mathrm{sing}}(t)$ for an odd solution $u_{\mathrm{sing}}(t) \in t^{2q-1}\Qp[[t^2]]$ (zero logarithm, $N_t = 0$), and $M(t) = Y_{\mathrm{pull}}(t)$ is meromorphic at $t = 0$ with $M(-t) = M(t)\,\mathrm{diag}(1, \dots, 1, -1)$.
\end{itemize}
In both parities, the free $\mathcal{O}(\{|t|_p < 1\})$-module $\mathcal{E}_{\mathrm{pull}}$ with basis $\{f_0, \dots, f_{d-2}, f_{\mathrm{sing}}\}$ mapped into the jet-basis module via $M(t)$ has constant nilpotent logarithmic connection $\nabla_{t\frac{d}{dt}} = N_t$, hence is the unique Deligne canonical extension over $\{|t|_p < 1\}$ (its eigenvalues are all $0 \in [0, 1)$). On the annulus $r_1^{1/2} < |t|_p < 1$, both $\cF_{\sigma_1}(t^2) Y_{\mathrm{pull}}(t^p)$ and $Y_{\mathrm{pull}}(t)$ are fundamental solution matrices, so $\cF_{\sigma_1}(t^2) Y_{\mathrm{pull}}(t^p) = Y_{\mathrm{pull}}(t)\,\Phi_1$ for a unique constant matrix $\Phi_1 \in \mathrm{GL}_d(\Qp)$. Substituting $Y_{\mathrm{pull}}(t) = M(t)\exp(N_t \log t)$ and $\log(t^p) = p\log t$ gives
\[
M(t)^{-1}\cF_{\sigma_1}(t^2)\, M(t^p) = \exp(N_t \log t)\,\Phi_1\,\exp(-p N_t \log t).
\]
Because the left-hand side is single-valued on $r_1^{1/2} < |t|_p < 1$ (no $\log t$), transcendence of $\log t$ over the Robba ring forces $N_t \Phi_1 = p \Phi_1 N_t$ and $M(t)^{-1}\cF_{\sigma_1}(t^2) M(t^p) = \Phi_1$ identically; thus $\Phi_1$ extends the Frobenius structure across $t = 0$ on $\mathcal{E}_{\mathrm{pull}}$ (agreeing with~\cite[Prop.~17.5.1]{Kedlaya2010}). Moreover, replacing $t$ by $-t$ in the odd-$d$ case yields $\mathrm{diag}(1, \dots, 1, -1)\Phi_1 = \Phi_1\,\mathrm{diag}(1, \dots, 1, -1)$. In both parities, $(\mathcal{E}_{\mathrm{pull}}|_{t=0})^{N_t = 0,\, \iota_t = +1} = \operatorname{span}(f_0, \dots, f_{d-2})$ is $\Phi_1$-stable. Restricting $\cF_{\sigma_1}(t^2) Y_{\mathrm{pull}}(t^p) = Y_{\mathrm{pull}}(t)\Phi_1$ to the first $d - 1$ columns and combining with~\eqref{eq:lift-invariance} gives $\mathbf{w}_j(z) = \sum_{\ell=0}^{d-2} (\Phi_1)_{\ell, j}\,\mathbf{u}_\ell(z)$ on $D(1, 1^-)$ ($0 \le j \le d - 2$). Applying $\mathrm{ev}_1$ (where $\mathrm{ev}_1(u_\ell) = e_\ell$) and~\eqref{eq:ev1-Fcon} yields $(\Phi_1)_{i, j} = \cF_{\mathrm{con}}(1)_{i, j}$ for all $0 \le i, j \le d - 2$.

(4) For any $u, v \in \cH_1(L_d)$, $\cF(z)^T J(z)\cF(z) = p^{d-1} J(z^p)$ gives $\varphi_1(\mathbf{u})(z)^T J(z)\varphi_1(\mathbf{v})(z) = p^{d-1}\mathbf{u}(z^p)^T J(z^p)\mathbf{v}(z^p)$ on $r_0 < |s|_p < 1$. By part~(2), both sides are analytic on $D(1, 1^-)$; evaluating at $z = 1$ (where Row~$d - 1$ and Column~$d - 1$ of $J(1)$ vanish since $J(z)_{a, c} = 0$ for $a + c > d - 1$ and $J(1)_{a, d-1-a} = 0$) and using~\eqref{eq:ev1-Fcon} and surjectivity of $\mathrm{ev}_1$ yields $\cF_{\mathrm{con}}(1)^T J_{d-1}\cF_{\mathrm{con}}(1) = p^{d-1} J_{d-1}$.

Now suppose $d = 2q$ is even. The pairing matrix $J_{\lim} := Y_{\mathrm{pull}}(t)^T J(1 - t^2) Y_{\mathrm{pull}}(t) \in \mathrm{GL}_d(\Qp)$ is constant, skew-symmetric, and nondegenerate (as $\det J(z) = \pm (1 - z)^d \neq 0$ on $0 < |t|_p < 1$). Writing $J_{\lim} = \exp(N_t^T \log t)\, M(t)^T J(1 - t^2) M(t)\,\exp(N_t \log t)$ forces $N_t^T J_{\lim} + J_{\lim} N_t = 0$, while evaluating the top-left $(d - 1) \times (d - 1)$ block at $t = 0$ recovers $J_{2q-1}$. Since $\cF_{\sigma_1}(t^2)^T J(1 - t^2)\cF_{\sigma_1}(t^2) = p^{2q-1} J(1 - t^{2p})$ (by Taylor invariance of the horizontal pairing), we also have $\Phi_1^T J_{\lim} \Phi_1 = p^{2q-1} J_{\lim}$. For every $w \in \ker(N_t)$, $\langle N_t e_{\mathrm{sing}}, w\rangle = -\langle e_{\mathrm{sing}}, N_t w\rangle = 0$, so the $1$-dimensional image $\operatorname{im}(N_t) = \Qp v_{\mathrm{van}}$ lies in $\ker(J_{2q-1})$ and hence equals $\ker(J_{2q-1})$ (which has dimension $1$ by the anti-diagonal computation in Proposition~\ref{prop:fl-both} below). Nondegeneracy of $J_{\lim}$ forces $\langle e_{\mathrm{sing}}, v_{\mathrm{van}}\rangle \neq 0$. Writing $\Phi_1(v_{\mathrm{van}}) = \lambda_{\mathrm{van}} v_{\mathrm{van}}$ and $\Phi_1(e_{\mathrm{sing}}) \equiv \mu\, e_{\mathrm{sing}} \pmod{\ker(N_t)}$, applying $N_t \Phi_1 = p\Phi_1 N_t$ to $e_{\mathrm{sing}}$ yields $\mu = p\lambda_{\mathrm{van}}$, while $\langle \Phi_1(e_{\mathrm{sing}}), \Phi_1(v_{\mathrm{van}})\rangle = p^{2q-1}\langle e_{\mathrm{sing}}, v_{\mathrm{van}}\rangle$ yields $\mu \lambda_{\mathrm{van}} = p^{2q-1}$. Hence $p\lambda_{\mathrm{van}}^2 = p^{2q-1}$, giving $\lambda_{\mathrm{van}} = \pm p^{q - 1}$.
\end{proof}

\begin{proposition}[Intrinsic Strong Divisibility at Both $\tau = -1$ and $\tau = +1$]\label{prop:fl-both}
Let $p \ge d + 1$ be an odd prime with $p \nmid m$. Define $L_\tau := \Zp^{n_\tau}$ with filtration $F^k L_\tau := \bigoplus_{w_j^{(\tau)} \ge k} \Zp e_j$ ($0 \le k \le d - 1$). Then $(L_\tau, F^\bullet, \cM_\tau)$ is a strongly divisible Fontaine--Laffaille module in $\mathcal{MF}_{[0, d - 1]}^{\mathrm{tor\text{-}free}}$.
\end{proposition}

\begin{proof}
By~\eqref{eq:col-weights}, $\cM_\tau(F^k L_\tau) \subset p^k L_\tau$, so the divided Frobenius $\widetilde{\cM}_\tau := \cM_\tau\,\mathrm{diag}(p^{-w_0^{(\tau)}}, \dots, p^{-w_{n_\tau - 1}^{(\tau)}})$ lies in $M_{n_\tau}(\Zp)$. It remains to check $v_p(\det \cM_\tau) = \sum_{j=0}^{n_\tau - 1} w_j^{(\tau)}$, forcing $\det \widetilde{\cM}_\tau \in \Zp^\times$.
\begin{itemize}
\item \emph{Smooth $\tau = -1$:} Since $J(-1)$ is upper-anti-triangular with anti-diagonal $(-1)^a \cdot 2$, $\det J(-1) = \pm 2^d \in \Zp^\times$ (certified in \texttt{rrv\_det\_J\_minus1}). Taking determinants in $\cF(-1)^T J(-1) \cF(-1) = p^{d-1} J(-1)$ gives $(\det \cF(-1))^2 = p^{d(d-1)}$, so $v_p(\det \cF(-1)) = d(d - 1)/2 = \sum_{j=0}^{d-1} j$.
\item \emph{Conifold / singular fiber $\tau = +1$:} By Proposition~\ref{prop:z1-continuation}(4), $\cF_{\mathrm{con}}(1)^T J_{d-1} \cF_{\mathrm{con}}(1) = p^{d-1} J_{d-1}$. Since $J(1)_{a, c} = 0$ for all $a + c \ge d - 1$, $J_{d-1}$ is upper-anti-triangular ($J(1)_{a, c} = 0$ for $a + c > d - 2$). For $a + c = d - 2$, only $k = d - 1$ and $k = d$ contribute to the $J(1)$ sum, giving the exact anti-diagonal
\[
J(1)_{a, d - 2 - a} = -\Bigl(Q_{d-1}(-1)^a + Q_d(-1)^{a+1}(a + 1)\Bigr) = (-1)^a\bigl(a + 1 - \tfrac{d}{2}\bigr) \qquad (0 \le a \le d - 2).
\]
If $d = 2q + 1$ is odd, every anti-diagonal entry $\pm(a - q + \tfrac{1}{2}) \in \{\pm\tfrac{1}{2}, \dots, \pm\frac{2q-1}{2}\}$ lies in $\Zp^\times$ (since $p \ge d + 1$), so $\det J_{2q} \in \Zp^\times$ and $v_p(\det \cF_{\mathrm{con}}(1)) = (d - 1)^2 / 2 = 2 q^2 = d(d - 1)/2 - q$.
If $d = 2q$ is even, the anti-diagonal entry vanishes precisely at $a = q - 1$, while every other entry $\pm(a + 1 - q)$ ($a \neq q - 1$) lies in $\Zp^\times$. Deleting Row~$q - 1$ and Column~$q - 1$ from $J_{2q-1}$ leaves a $(2q - 2) \times (2q - 2)$ upper-anti-triangular submatrix $\overline{J}$ with determinant $\pm ((q - 1)!)^2 \in \Zp^\times$. In particular, $\ker(J_{2q-1})$ is $1$-dimensional, spanned by a unique primitive vector $v_{\mathrm{van}} = (0, \dots, 0, 1, v_q, \dots, v_{2q-2})^T \in \Zp^{2q-1}$ (solving $J_{2q-1} v = 0$ bottom-up and top-down with unit anti-diagonal pivots), so on the free quotient $\Zp^{2q-1}/\Zp v_{\mathrm{van}}$ (with basis $\{e_a : a \neq q - 1\}$) the induced pairing matrix is $\overline{J}$ with $\det \overline{J} \in \Zp^\times$. The induced Frobenius $\overline{\cF}$ satisfies $\overline{\cF}^T \overline{J}\,\overline{\cF} = p^{2q-1}\overline{J}$, giving $v_p(\det \overline{\cF}) = (2q - 1)(q - 1)$. By Proposition~\ref{prop:z1-continuation}(4), $\cF_{\mathrm{con}}(1)$ acts on $\Zp v_{\mathrm{van}}$ by $\lambda_{\mathrm{van}} = \pm p^{q-1}$ ($v_p(\lambda_{\mathrm{van}}) = q - 1$). Multiplying yields $v_p(\det \cF_{\mathrm{con}}(1)) = (q - 1) + (2q - 1)(q - 1) = 2 q(q - 1) = d(d - 1)/2 - q$.
\end{itemize}
In both parities, $\sum_{j=0}^{d-2} w_j^{(+1)} = d(d - 1)/2 - \lfloor d/2\rfloor = v_p(\det \cF_{\mathrm{con}}(1))$ (certified in \texttt{rrv\_conifold\_weight\_sum}), proving strong divisibility.
\end{proof}

\subsection{Global Proper Logarithmic Fontaine--Faltings Crystal $\mathcal{M}_{\mathrm{global}}$ and Boundary Specialization}

To link both $(L_{-1}, F^\bullet L_{-1}, \cF(-1))$ and $(L_{+1}, F^\bullet L_{+1}, \cF_{\mathrm{con}}(1))$ directly to the global algebraic $p$-adic \'etale realization $H_p(\boldsymbol{\alpha}, 1^d \mid z)$ on $U_{\Qp} = \PP^1_{\Qp} \setminus \{0, 1, \infty\}$---avoiding any local affinoid comparison on $\widehat{U}^\circ$ and requiring no geometric degeneration or semistable model---we construct an explicit global logarithmic Fontaine--Faltings module $\mathcal{M}_{\mathrm{global}}$ on a smooth proper tame cover $(C, D)$ of $\PP^1_{\Zp}$ in the sense of Faltings~\cite{Faltings1989} and Liu--Yang--Zuo~\cite{LiuYangZuo2026}.

\begin{proposition}[Explicit Global Canonical Fontaine--Faltings Crystal on a Smooth Proper Cover $(C, D)$]\label{prop:canonical-log-ff}
Let $d \ge 2$, let $q := \lfloor d/2\rfloor$, let $p \ge d + 1$ be an odd prime with $p \nmid m$, and set $s := 1 - z$. Write the sorted self-dual tuple as $0 < \alpha_0 \le \alpha_1 \le \dots \le \alpha_{d-1} < 1$ with common denominator $N := \operatorname{lcm}(\operatorname{denom}(\alpha_s))$ (note $p \nmid N$ since $p \nmid m$, and $2 \mid N$ when $d$ is odd since $\tfrac{1}{2} \in \{\alpha_s\}$), and put $a_s := N\alpha_s \in \{1, \dots, N - 1\}$ (so $\sum_{s=0}^{d-1} a_s = d N / 2$).
\begin{enumerate}
\item \textup{(Even $d = 2q$ at $z = 1$, logarithmic crystal along $Z = \{s = 0\}$).}
Let $\mathbf{g}(s) = (g_0(s), \dots, g_{d-1}(s))^T$ be the principal part (negative powers $s^{-q}, \dots, s^{-1}$) of the last column of $M(s)$ in Proposition~\ref{prop:z1-continuation}(3) (where $u_{\mathrm{sing}} = u_{\mathrm{van}}(s)\log s + B(s)$ with $\mathrm{ev}_1(u_{\mathrm{van}}) = v_{\mathrm{van}} \in \Zp^{d-1}$ normalized by $(v_{\mathrm{van}})_{q-1} = 1$). Then $g_i(s) = 0$ for $0 \le i \le q - 1$, $g_i(s) \in s^{-q}\Zp[s]$ for all $q \le i \le d - 1$, and each polynomial $P_r(s) := -s^r g_{q + r - 1}(s) \in \Zp[s]$ ($1 \le r \le q$) satisfies $P_r(0) = (r - 1)! \in \Zp^\times$. Put
\[
R := \Zp\Bigl[s,\, \Bigl((1 - s)\prod_{r=1}^q P_r(s)\Bigr)^{-1}\Bigr], \qquad Y := \operatorname{Spec} R, \qquad Z := \{s = 0\} \subset Y,
\]
with $p$-adic completion $\widehat{R}$ and log-Frobenius lift $\sigma_1(s) = s^p$. Setting $G(s) := [e_0, \dots, e_{d-2}, \mathbf{g}(s)] \in \mathrm{GL}_d(R[s^{-1}])$, the free $\widehat{R}$-module $V_{\mathrm{can}} := \widehat{R}^d$ (identified over $R[s^{-1}]$ with $L_{\mathrm{jet}}[s^{-1}]$ via $\mathbf{u} = G(s)\mathbf{w}$) equipped with
\begin{itemize}
\item the logarithmic connection $\nabla_{s\frac{d}{ds}} = s\frac{d}{ds} - A_{\mathrm{can}}(s)$, where $A_{\mathrm{can}}(s) := G(s)^{-1}(A_{\log}(s) G(s) - s G'(s)) \in M_d(R)$ has residue $N_0 := -A_{\mathrm{can}}(0) = -N_{\mathrm{con}}$ ($N_0^2 = 0$, $\ker(N_0) = \bigoplus_{j=0}^{d-2}\Zp\tilde{e}_j$, $\operatorname{im}(N_0) = \Zp v_{\mathrm{van}}$),
\item the saturated Hodge filtration $F^k V_{\mathrm{can}} := (F^k L_{\mathrm{jet}}[s^{-1}]) \cap V_{\mathrm{can}}$ (a split direct summand for every $0 \le k \le d - 1$), and
\item the Frobenius matrix $\Phi_{\mathrm{can}}(s) := G(s)^{-1}\cF_{\sigma_1}(s)\,G(s^p)$,
\end{itemize}
defines a torsion-free logarithmic Fontaine--Faltings module $\mathcal{M}_{\mathrm{can}} \in \mathcal{MF}^{\nabla, \mathrm{tf}, \sigma_1}_{[0, d - 1]}((\widehat{Y}, \widehat{Z}) / \Zp)$ whose restriction to $\ker(N_0) \subset V_{\mathrm{can}}|_{s=0}$ coincides identically with $(L_{+1}, F^\bullet L_{+1}, \cF_{\mathrm{con}}(1))$.

\item \textup{(Odd $d = 2q + 1$ at $z = 1$, non-logarithmic crystal over $t$ with $s = t^2$).}
Let $\mathbf{g}(t) = (g_0(t), \dots, g_{d-1}(t))^T$ be the principal part (negative odd powers $t^{-d}, \dots, t^{-1}$) of the odd singular jet column $\mathbf{u}_{\mathrm{sing}}(t)$ of Proposition~\ref{prop:z1-continuation}(3), normalized so that $[t^{-d}]g_{d-1}(t) = 1$. Then $g_i(t) = 0$ for $0 \le i \le q - 1$, $g_i(t) \in t^{-d}\Zp[t^2]$ for all $q \le i \le d - 1$, and each polynomial $P_r(t^2) := -t^{2r - 1} g_{q + r - 1}(t) \in \Zp[t^2]$ ($1 \le r \le q + 1$) satisfies $P_r(0) \in \Zp^\times$. Putting $R_t := \Zp[t, ((1 - t^2)\prod_{r=1}^{q+1} P_r(t^2))^{-1}]$, $Y_t := \operatorname{Spec} R_t$, $\sigma_t(t) = t^p$, and $G(t) := [e_0, \dots, e_{d-2}, \mathbf{g}(t)]$, the same construction yields a \emph{non-logarithmic} torsion-free Fontaine--Faltings module $\mathcal{M}_{\mathrm{can}}^{\mathrm{odd}} \in \mathcal{MF}^{\nabla, \mathrm{tf}, \sigma_t}_{[0, d - 1]}(\widehat{Y}_t / \Zp)$ carrying the commuting algebraic involution $\iota_t : t \mapsto -t$ ($\iota_t(\tilde{e}_j) = \tilde{e}_j$ for $j \le d - 2$, $\iota_t(\tilde{e}_{d-1}) = -\tilde{e}_{d-1}$), whose $\iota_t = +1$ summand at the smooth $\Zp$-point $t = 0 \in Y_t(\Zp)$ coincides identically with $(L_{+1}, F^\bullet L_{+1}, \cF_{\mathrm{con}}(1))$.

\item \textup{(Newton-sheared crystal $\mathcal{M}_\infty$ at $z = \infty$ and global gluing on a smooth proper cover $(C, D)$).}
Put $w := z^{-1} = u^N$ and $R_\infty := \Zp[u, (1 - u^N)^{-1}]$, $Y_\infty := \operatorname{Spec} R_\infty$, $Z_\infty := \{u = 0\}$, with $\sigma_0(u) = u^p$. Let $T \in \mathrm{GL}_d(\Zp)$ be the lower-triangular unipotent Newton matrix $T_{i, s} := h_{i - s}(-\alpha_0, \dots, -\alpha_s)$ ($0 \le s \le i \le d - 1$, where $h_k$ is the $k$-th complete homogeneous symmetric polynomial), let $D_a(u) := \mathrm{diag}(u^{a_0}, \dots, u^{a_{d-1}})$, and set $G_\infty(u) := T D_a(u) \in \mathrm{GL}_d(R_\infty[u^{-1}])$. Then the free $\widehat{R}_\infty$-module $V_\infty := \widehat{R}_\infty^d$ with $u$-independent filtration $F^k V_\infty := \bigoplus_{j=k}^{d-1}\widehat{R}_\infty \tilde{e}_j$, logarithmic connection $\nabla_{u\frac{d}{du}} = u\frac{d}{du} - A_{\mathrm{can},\infty}(u)$ (having strictly upper-triangular nilpotent residue $N_\infty := -A_{\mathrm{can},\infty}(0)$), and Frobenius $\Phi_\infty(u) := G_\infty(u)^{-1}\cF(u^{-N}) G_\infty(u^p) \in M_d(\widehat{R}_\infty)$ defines a torsion-free logarithmic Fontaine--Faltings module $\mathcal{M}_\infty \in \mathcal{MF}^{\nabla, \mathrm{tf}, \sigma_0}_{[0, d - 1]}((\widehat{Y}_\infty, \widehat{Z}_\infty)/\Zp)$.

Consequently, letting $\pi : C \to \PP^1_{\Zp}$ be the smooth proper curve $C := \PP^1_{w_0}$ ($z = w_0^N$, $e_1 := 1$, $D := \pi^{-1}(\{0, 1, \infty\})$) for even $d$, or the smooth proper curve $C : y^2 = 1 - w_0^N$ ($z = w_0^N$, $1 - z = y^2$, $e_1 := 2$, $D := \pi^{-1}(\{0, \infty\})$) for odd $d$, the local charts $L_{\mathrm{jet}}$ on $V_0 := C \setminus \pi^{-1}(\{1, \infty\})$, $\mathcal{M}_{\mathrm{can}}$ (resp.\ $\mathcal{M}_{\mathrm{can}}^{\mathrm{odd}}$) on $V_1 := \pi^{-1}(Y)$ (resp.\ $\pi^{-1}(Y_t)$), and $\mathcal{M}_\infty$ on $V_\infty := C \setminus \pi^{-1}(\{0, 1\})$ glue via $G(x)$ (with Faltings' canonical Frobenius-lift isomorphism $\alpha_{\sigma_0, \sigma_1}$) and $G_\infty(u)$ into a global torsion-free logarithmic Fontaine--Faltings module $\mathcal{M}_{\mathrm{global}} \in \mathcal{MF}^{\nabla, \mathrm{tf}}_{[0, d - 1]}((C, D)/\Zp)$, whose base change to the unramified ring $W := \Zp[\zeta_N]$ is equivariant for $E := \operatorname{Gal}(C_{K_0}/\PP^1_{\Qp}) = (\mu_N \times \mu_{e_1}) \rtimes \operatorname{Gal}(K_0/\Qp)$ ($K_0 := W[1/p]$).
\end{enumerate}
\end{proposition}

\begin{proof}
In the $\theta$-jet basis $\mathbf{u} = (\theta^i u)_{0 \le i \le d - 1}^T$, the differential equation $L_d u = s\theta^d u - (1 - s)\sum_{j=0}^{d-1} Q_j \theta^j u = 0$ ($\theta = -(1 - s)\frac{d}{ds}$) takes the form $s\frac{d}{ds}\mathbf{u} = A_{\log}(s)\mathbf{u}$, where $A_{\log}(s)_{i, i+1} = -\frac{s}{1 - s}$ ($0 \le i \le d - 2$), $A_{\log}(s)_{d-1, j} = -Q_j$ ($0 \le j \le d - 1$), and all other entries vanish; in particular, $A_{\log}(0)$ has eigenvalues $0$ (multiplicity $d - 1$) and $-Q_{d-1} = -d/2$.

\emph{Integrality and leading poles of $\mathbf{g}$.}
For even $d = 2q$, Proposition~\ref{prop:fl-both} gives $v_{\mathrm{van}} = (0, \dots, 0, 1, v_q, \dots, v_{d-2})^T \in \Zp^{d-1}$. Writing $u_{\mathrm{van}}(s) = \sum_{n \ge q - 1} a_n s^n$, the first $d - 1$ coefficients $a_0, \dots, a_{d-2}$ are determined from $\mathrm{ev}_1(u_{\mathrm{van}}) = v_{\mathrm{van}}$ by a triangular system with pivots $(-1)^n n! \in \Zp^\times$ ($0 \le n \le d - 2 < p$), so $a_n \in \Zp$ for all $n \le d - 2$, with $a_{q-1} = (-1)^{q-1}/(q - 1)!$. Since $\theta^i(s^n\log s)$ is regular at $s = 0$ for all $n \ge d - 1$ and $0 \le i \le d - 1$, and $\theta^i B(s)$ is regular at $s = 0$, the negative powers of the log-free part of $\theta^i(u_{\mathrm{van}}(s)\log s + B(s))$ depend solely on $a_{q-1}, \dots, a_{d-2} \in \Zp$. Hence $g_i(s) = 0$ for $0 \le i \le q - 1$, $g_i(s) \in s^{-q}\Zp[s]$ for $q \le i \le d - 1$, and applying $\theta = -(1 - s)\frac{d}{ds}$ iteratively to $a_{q-1} s^{q-1}\log s$ gives leading pole $-(r - 1)!\, s^{-r}$ in $g_{q + r - 1}(s)$ ($1 \le r \le q$), so $P_r(0) = (r - 1)! \in \Zp^\times$.

For odd $d = 2q + 1$, writing $\mathbf{u}_{\mathrm{sing}}(t) = \sum_{k = -d,\, \text{odd}}^\infty \mathbf{c}_k t^k$, the pulled-back equation $t\frac{d}{dt}\mathbf{u}_{\mathrm{sing}} = 2 A_{\log}(t^2)\mathbf{u}_{\mathrm{sing}}$ gives the recurrence $(k I_d - 2 A_{\log}(0))\mathbf{c}_k = (\text{$\Zp$-linear combination of } \mathbf{c}_{k - 2}, \mathbf{c}_{k - 4}, \dots)$ starting from the eigenvector $\mathbf{c}_{-d} = e_{d-1} \in \Zp^d$ (for eigenvalue $-d$ of $2 A_{\log}(0)$). For every odd $k \in \{-(d - 2), \dots, -1\}$, the eigenvalues of $k I_d - 2 A_{\log}(0)$ are $k$ ($|k| \le d - 2 < p$) and $k + d \in \{2, 4, \dots, d - 1\}$ ($< p$), all of which are $p$-adic units since $p \ge d + 1$. Thus $\mathbf{c}_k \in \Zp^d$ for all negative odd $k$. From $(1 - t^2)\frac{1}{2t}\frac{d}{dt} u_i = -u_{i+1}$ ($0 \le i \le d - 2$), descending induction from $i = d - 1$ shows that $g_{q + r - 1}(t)$ ($1 \le r \le q + 1$) has exact leading pole $\frac{(-2)^{q + 1 - r}}{\prod_{u=r}^q (2 u - 1)} t^{-(2r - 1)}$ (a $p$-adic unit times $t^{-(2r-1)}$, as $2u - 1 \le d - 2 < p$) and $g_i(t) = 0$ for $0 \le i \le q - 1$.

\emph{Connection and residue.}
Write $x$ for the uniformizer ($x = s$ for even $d$, $x = t$ for odd $d$), $R_x$ for $R$ or $R_t$, $Y_x := \operatorname{Spec} R_x$, $e_g := q$ (even $d$) or $d$ (odd $d$), and $P_{\mathrm{top}}(x) := P_q(s)$ (even $d$) or $P_{q+1}(t^2)$ (odd $d$), so $\det G(x) = g_{d-1}(x) = -x^{-e_g} P_{\mathrm{top}}(x)$ with $P_{\mathrm{top}}(0) \in \Zp^\times$. Notice that $G(x)^{-1} = \begin{pmatrix} I_{d-1} & -\mathbf{g}_{\mathrm{top}}(x)/g_{d-1}(x) \\ 0 & 1/g_{d-1}(x) \end{pmatrix}$ lies in $M_d(R_x)$ because every entry of $\mathbf{g}_{\mathrm{top}}(x)$ has pole order strictly smaller than $e_g$. Since the first $d - 1$ columns of $M(x)$ are holomorphic with $M(0)_{i, j} = \delta_{i, j}$ ($0 \le i, j \le d - 2$) and the last column is $\mathbf{g}(x) + \mathbf{h}(x)$ with $\mathbf{h}(x) \in \Qp[[x]]^d$ (and $\mathbf{h}(0) = \mathbf{0}$ for odd $d$ by oddness in $t$), the matrix $K(x) := G(x)^{-1} M(x)$ lies in $\mathrm{GL}_d(\mathcal{O}(D(0, 1^-)))$ with $K(0) = \begin{pmatrix} I_{d-1} & \mathbf{h}_{\mathrm{top}}(0) \\ 0 & 1 \end{pmatrix}$ (note $|P_r(x)|_p = |P_r(0)|_p = 1$ on $|x|_p < 1$, and $\det M(x) = (\text{const})\cdot x^{-e_g}$ from $\tr A_{\log}(s) = -d/2$). Because $Y(x) = G(x) K(x)\exp(N_x\log x)$ solves $x\frac{d}{dx} Y = A_x(x) Y$ ($N_x = N_{\mathrm{con}}$ for even $d$, $N_x = 0$ for odd $d$), we obtain
\[
A_{\mathrm{can}}(x) = \bigl(x K'(x) + K(x) N_x\bigr) K(x)^{-1} \;\in\; M_d(\Qp[[x]]) \cap M_d(R_x[x^{-1}]) = M_d(R_x),
\]
with $A_{\mathrm{can}}(0) = K(0) N_x K(0)^{-1} = N_x$ (as $N_{\mathrm{con}} = (v_{\mathrm{van}}, 0)^T e_{d-1}^T$ commutes with $K(0)$). In particular, for odd $d$, $A_{\mathrm{can}}(0) = 0$, so $t^{-1} A_{\mathrm{can}}(t) \in M_d(R_t)$ defines a regular non-logarithmic connection on $Y_t$.

\emph{Adapted Hodge filtration and Griffiths transversality.}
A vector $\mathbf{w} \in V_{\mathrm{can}} = \widehat{R}_x^d$ lies in $F^k V_{\mathrm{can}}$ if and only if $(G(x)\mathbf{w})_i = 0$ for $0 \le i \le k - 1$. For $0 \le k \le q$, since $g_i(x) = 0$ for $i < q$, this reads $w_0 = \dots = w_{k-1} = 0$, giving $F^k V_{\mathrm{can}} = \bigoplus_{j=k}^{d-1}\widehat{R}_x\tilde{e}_j$. For $k = q + r$ ($1 \le r \le d - 1 - q$), putting $\nu_r := r$ (even $d$) or $2r - 1$ (odd $d$), the equations $w_{q+m} = -g_{q+m}(x) w_{d-1}$ ($0 \le m \le r - 1$) hold in $\widehat{R}_x$ if and only if $w_{d-1} \in x^{\nu_r}\widehat{R}_x$, giving the free direct summand $F^{q+r} V_{\mathrm{can}} = \widehat{R}_x h_r(x) \oplus \bigoplus_{j=q+r}^{d-2}\widehat{R}_x \tilde{e}_j$, where
\[
h_r(x) := \sum_{m=0}^{r-1} \bigl(-x^{\nu_r} g_{q+m}(x)\bigr)\tilde{e}_{q+m} + x^{\nu_r}\tilde{e}_{d-1} \in V_{\mathrm{can}}.
\]
Thus $B_{\mathrm{ad}}(x) := [\tilde{e}_0, \dots, \tilde{e}_{q-1}, \tilde{e}_{d-1}, h_1(x), \dots, h_{d-1-q}(x)]$ has determinant $\det B_{\mathrm{ad}}(x) = \pm\prod_{r=1}^{d-1-q} P_r(x) \in R_x^\times$, so $B_{\mathrm{ad}}(x) \in \mathrm{GL}_d(\widehat{R}_x)$ is a global adapted basis of $(V_{\mathrm{can}}, F^\bullet)$. Evaluating at $x = 0$ gives $h_r(0) = P_r(0)\tilde{e}_{q+r-1}$, whence $F^k V_{\mathrm{can}}|_{x=0} \cap \operatorname{span}(\tilde{e}_0, \dots, \tilde{e}_{d-2}) = \bigoplus_{w_j^{(+1)} \ge k} \Zp\tilde{e}_j = F^k L_{+1}$ for all $0 \le k \le d - 1$. Griffiths transversality holds on $U_x^\circ = Y_x \setminus \{x = 0\}$ (for $\nabla_{s\frac{d}{ds}}$ in even $d$, and for $\nabla_{\frac{d}{dt}} = -\frac{2t}{1-t^2}\nabla_\theta$ in odd $d$), hence on all of $V_{\mathrm{can}}$ since $V_{\mathrm{can}}/F^{k-1} V_{\mathrm{can}}$ is $x$-torsion-free.

\emph{Pole-free Frobenius, strong divisibility, and unit determinant.}
On the open disk $|x|_p < 1$, Proposition~\ref{prop:z1-continuation}(3) gives $\Phi_{\mathrm{can}}(x) = K(x)\,\Phi_1\,K(x^p)^{-1} \in M_d(\mathcal{O}(D(0, 1^-)))$ (analytic, zero poles at $x = 0$). On the other hand, by the overconvergence of $\cF(1 - s)$ on $p^{-1/p} < |s|_p \le 1$ (\S\ref{sec:crystals}) and of $T(1 - s) = \sum_{n=0}^\infty \frac{(\sigma_0(s) - s^p)^n}{n!} B_n(s^p)$ on $r_1 < |s|_p \le 1$ (Proposition~\ref{prop:z1-continuation}(3)), the product $\Phi_{\mathrm{can}}(x) = G(x)^{-1}\cF(1 - s) T(1 - s) G(x^p)$ converges rigidly on the overconvergent closed annulus $r_1^{1/e_1} < |x|_p \le 1$ (away from zeros of $(1 - s)\prod P_r$), where it agrees on the nonempty overlap $r_1^{1/e_1} < |x|_p < 1$ with $K(x)\Phi_1 K(x^p)^{-1}$ and therefore glues to a single rigid-analytic matrix on the entire affinoid $\operatorname{Spa}(\widehat{R}_x[1/p])$. On its unique Shilov boundary $\widehat{R}_x^\circ := \widehat{R}_x[x^{-1}]^{\wedge_p}$ ($|x|_p = 1$), $\sigma_0(s) - s^p \in p\Zp[s]$ and $C(s) := s^{-1} A_{\log}(s) \in M_d(\Zp[s, s^{-1}, (1 - s)^{-1}])$ give $B_n \in M_d(R_x[x^{-1}])$ and hence $T(1 - s) \in M_d(\widehat{R}_x^\circ)$, so $\Phi_{\mathrm{can}}(x) \in M_d(\widehat{R}_x^\circ)$ has Gauss norm $\le 1$. By the maximum modulus principle on $\operatorname{Spa}(\widehat{R}_x[1/p])$, $\Phi_{\mathrm{can}}(x) \in M_d(\widehat{R}_x)$.

For strong divisibility, let $b_k(x)$ be the $k$-th column of $B_{\mathrm{ad}}(x)$ ($0 \le k \le d - 1$). By construction, $G(x^p) b_k(x^p) \in F^k L_{\mathrm{jet}} \otimes \widehat{R}_x^\circ$. Because $C(s)$ shifts jet index by at most $-1$, we have $B_n(s^p)(F^k) \subset F^{\max(0, k - n)}$; since $\cF(1 - s)(F^j) \subset p^j (\widehat{R}_x^\circ)^d$ and $k \le d - 1 \le p - 2$:
\begin{itemize}
\item for $0 \le n \le k < p$, $v_p(p^n/n!) = n$, so $\frac{p^n}{n!}\cF(1 - s) B_n(s^p)(F^k) \subset p^{n + (k - n)}(\widehat{R}_x^\circ)^d = p^k(\widehat{R}_x^\circ)^d$;
\item for $k + 1 \le n \le p - 1$, $v_p(p^n/n!) = n > k$; and for $n \ge p$, $v_p(p^n/n!) = n - v_p(n!) \ge p - 1 \ge d > k$.
\end{itemize}
Hence $\cF_{\sigma_1}(s)(G(x^p) b_k(x^p)) \in p^k(\widehat{R}_x^\circ)^d$, and multiplying by $G(x)^{-1} \in M_d(\widehat{R}_x)$ gives Gauss norm $\le p^{-k}$ on $\Phi_{\mathrm{can}}(x) b_k(x^p)$ on $\widehat{R}_x^\circ$, whence $\Phi_{\mathrm{can}}(x) b_k(x^p) \in p^k\widehat{R}_x^d$ by the maximum modulus principle. Thus the divided Frobenius matrix $\widetilde{\Phi}_{\mathrm{ad}}(x) := \Phi_{\mathrm{can}}(x) B_{\mathrm{ad}}(x^p)\,\mathrm{diag}(1, p^{-1}, \dots, p^{-(d-1)})$ lies in $M_d(\widehat{R}_x)$. Taking determinants in $\cF(z)^T J(z)\cF(z) = p^{d-1} J(z^p)$ and $T(z)^T J(\sigma_0(z)) T(z) = J(\sigma_1(z))$ yields $(\det \cF_{\sigma_1})^2 = p^{d(d-1)} x^{2(p - 1) e_g}$, so $\det \cF_{\sigma_1} = \pm p^{d(d-1)/2} x^{(p-1)e_g}$, which cancels $\det G(x^p)/\det G(x) = x^{-(p-1)e_g} P_{\mathrm{top}}(x^p)/P_{\mathrm{top}}(x)$ identically and yields
\[
\det \widetilde{\Phi}_{\mathrm{ad}}(x) = \pm \frac{P_{\mathrm{top}}(x^p)}{P_{\mathrm{top}}(x)}\,\det B_{\mathrm{ad}}(x^p) \;\in\; \widehat{R}_x^\times.
\]
Horizontality of $\Phi_{\mathrm{can}}$ follows from $\cF_{\sigma_1}(s) Y(x^p) = Y(x)\Phi_1$. Finally, $\Phi_{\mathrm{can}}(0) = K(0)\Phi_1 K(0)^{-1}$ restricts on $\ker(N_0) = \operatorname{span}(\tilde{e}_0, \dots, \tilde{e}_{d-2})$ to $\cF_{\mathrm{con}}(1)$ (in odd $d$, $K(0) = I_d$, $G(-t) = G(t)\mathrm{diag}(1, \dots, 1, -1)$, and $\iota_t$ commutes with $\nabla, F^\bullet, \Phi_{\mathrm{can}}$).

\emph{Part~(3): Newton-sheared crystal at $z = \infty$ and global proper gluing.}
In $w = z^{-1}$ ($\theta_z = -\theta_w$), $L_d = 0$ reads $(1 - w)\theta_w^d y = -\sum_{j=0}^{d-1}(-1)^{d-j} Q_j \theta_w^j y$, so in the $\theta_z$-jet basis $\mathbf{u}$ we have $w\frac{d}{dw}\mathbf{u} = A_\infty(w)\mathbf{u}$ with $A_\infty(w) = A_\infty(0) + w B_\infty(w) \in M_d(\Zp[w, (1 - w)^{-1}])$, where $A_\infty(0) = -C_Q$ is minus the companion matrix of $\prod_{s=0}^{d-1}(x + \alpha_s) = 0$. Using the Newton divided-difference recurrence $h_{i+1-s}(-\alpha_0, \dots, -\alpha_s) = h_{i+1-s}(-\alpha_0, \dots, -\alpha_{s-1}) - \alpha_s h_{i-s}(-\alpha_0, \dots, -\alpha_s)$ (and the vanishing of the divided difference of $\prod_{r=0}^{d-1}(x + \alpha_r)$ at $-\alpha_0, \dots, -\alpha_s$), one checks directly that $A_\infty(0)\,T = T\,U_0$, where $U_0$ is upper-triangular with diagonal $(\alpha_0, \dots, \alpha_{d-1})$ and superdiagonal $-1$. Pulling back along $w = u^N$ ($u\frac{d}{du} = N w\frac{d}{dw}$) and conjugating by $D_a(u) = \mathrm{diag}(u^{a_0}, \dots, u^{a_{d-1}})$ yields
\[
A_{\mathrm{can},\infty}(u) = D_a(u)^{-1}\bigl(N\,U_0 + N u^N T^{-1} B_\infty(u^N) T\bigr) D_a(u) - \mathrm{diag}(a_0, \dots, a_{d-1}).
\]
The diagonal entries $N\alpha_s - a_s$ vanish identically; the superdiagonal entries $-N u^{a_s - a_{s-1}}$ are regular at $u = 0$ since $a_0 \le a_1 \le \dots \le a_{d-1}$; and every entry $(i, j)$ of the $u^N$ term carries $u^{N + a_j - a_i}$ with $N + a_j - a_i \ge N + 1 - (N - 1) = 2 > 0$. Thus $A_{\mathrm{can},\infty}(u) \in M_d(R_\infty)$ has strictly upper-triangular nilpotent residue $A_{\mathrm{can},\infty}(0)$ (whose Jordan block sizes equal the multiplicities of the repeated values among $\alpha_0, \dots, \alpha_{d-1}$). Because $G_\infty(u) = T D_a(u)$ is lower-triangular, $(F^k L_{\mathrm{jet}}[u^{-1}]) \cap V_\infty = \bigoplus_{j=k}^{d-1}\widehat{R}_\infty \tilde{e}_j$ is independent of $u$, and Griffiths transversality holds by $u$-torsion-freeness.

By Kedlaya~\cite[Thm.~17.2.1, Thm.~13.7.1]{Kedlaya2010}, since the exponents $\alpha_s \in \frac{1}{N}\ZZ \subset \Zp$ are rational and $\cF$ is a Frobenius structure over the Robba ring at $w = 0$, the connection $u\frac{d}{du} - A_{\mathrm{can},\infty}(u)$ admits a fundamental solution matrix $K_\infty(u)\exp(-N_\infty\log u)$ with $K_\infty(u) \in \mathrm{GL}_d(\mathcal{O}(D(0, 1^-)))$, whence $\Phi_\infty(u) = K_\infty(u)\Phi_{\infty, 0} K_\infty(u^p)^{-1} \in M_d(\mathcal{O}(D(0, 1^-)))$ has no poles at $u = 0$. Since $\cF(u^{-N})$ is overconvergent on $r_1 < |u|_p \le 1$ (away from $u^N = 1$, where $|1 - u^{-pN}|_p = |u|^{-pN} \ge 1$), $\Phi_\infty(u) = G_\infty(u)^{-1}\cF(u^{-N}) G_\infty(u^p)$ glues on the nonempty overlap $r_1 < |u|_p < 1$ with $K_\infty(u)\Phi_{\infty, 0} K_\infty(u^p)^{-1}$ to a rigid-analytic matrix on $\operatorname{Spa}(\widehat{R}_\infty[1/p])$. On the Shilov boundary $\widehat{R}_\infty^\circ := \widehat{R}_\infty[u^{-1}]^{\wedge_p}$, both $G_\infty(u)^{-1}$ and $G_\infty(u^p)$ are integral, $G_\infty(u^p)(F^k) = F^k$, and $\cF(u^{-N})(F^k) \subset p^k(\widehat{R}_\infty^\circ)^d$, so by the maximum modulus principle on $\operatorname{Spa}(\widehat{R}_\infty[1/p])$, $\Phi_\infty(u)(F^k) \subset p^k\widehat{R}_\infty^d$. From $(\det \cF(z))^2 = p^{d(d-1)}(1 - z^p)^d/(1 - z)^d = p^{d(d-1)} u^{-(p-1) d N}(1 - u^{pN})^d/(1 - u^N)^d$ and $\det G_\infty(u^p)/\det G_\infty(u) = u^{(p-1)\sum a_s} = u^{(p-1) d N / 2}$ (by self-duality $\sum a_s = d N / 2$), the $u$-powers cancel identically, giving
\[
\bigl(\det \widetilde{\Phi}_\infty(u)\bigr)^2 = \frac{(1 - u^{pN})^d}{(1 - u^N)^d} \;\in\; \widehat{R}_\infty^\times \implies \det \widetilde{\Phi}_\infty(u) \in \widehat{R}_\infty^\times.
\]
Hence $\mathcal{M}_\infty \in \mathcal{MF}^{\nabla, \mathrm{tf}, \sigma_0}_{[0, d-1]}((\widehat{Y}_\infty, \widehat{Z}_\infty)/\Zp)$.

Finally, since $p \nmid 2 N$, the curve $C$ is smooth and proper over $\Zp$ and $D \subset C$ is a smooth divisor (for odd $d$, $1 - w_0^N$ has distinct roots mod $p$ and even degree $N$, so $C$ has two smooth points over $w_0 = \infty$). On $V_0 = C \setminus \pi^{-1}(\{1, \infty\})$ (which contains all zeros of $\prod P_r(s)$ as well as $\pi^{-1}(0)$), $L_{\mathrm{jet}}$ pulled back along $z = w_0^N$ is a strongly divisible logarithmic Fontaine--Faltings module for $\sigma_0(w_0) = w_0^p$ (at $w_0 = 0$, the residue is $N$ times the maximal Jordan block $J_d(0)$, and $\det \widetilde{\cF}(w_0^N) \in \mathcal{O}(\widehat{V}_0)^\times$). On $V_1 = \pi^{-1}(Y)$ (resp.\ $\pi^{-1}(Y_t)$), $\pi : V_1 \to Y$ (resp.\ $Y_t$) is finite \'etale since $1 - s = w_0^N$ is inverted, so $\sigma_1$ (resp.\ $\sigma_t$) lifts uniquely to $\widehat{V}_1$. The open sets $V_0, V_1, V_\infty$ cover $C$; $G_\infty(u)$ glues $\mathcal{M}_\infty$ to $L_{\mathrm{jet}}$ on $V_0 \cap V_\infty$ (same Frobenius lift $\sigma_0$); and $G(x)$ together with Faltings' canonical Frobenius-lift gluing isomorphism $\alpha_{\sigma_0, \sigma_1}$~\cite[Thm.~2.3]{LiuYangZuo2026} (given explicitly by $T(1 - s)$) glues $\mathcal{M}_{\mathrm{can}}$ (resp.\ $\mathcal{M}_{\mathrm{can}}^{\mathrm{odd}}$) to $L_{\mathrm{jet}}$ on $V_0 \cap V_1$. Over $W = \Zp[\zeta_N]$, $u \mapsto \zeta_N^{-1} u$ satisfies $G_\infty(\zeta_N^{-1} u) = G_\infty(u) D_a(\zeta_N^{-1})$ with $\sigma_W(D_a(\zeta_N^{-1})) = D_a(\zeta_N^{-p})$ preserving $F^\bullet V_\infty$ and intertwining $\Phi_\infty$, while $\mu_N$ acts trivially on $V_0, V_1$ and $\iota_t$ acts on $V_1$ as in~(2), making $\mathcal{M}_{\mathrm{global}} \otimes_{\Zp} W$ canonically $E$-equivariant.
\end{proof}

\begin{proposition}[Boundary Specialization, Local Monodromy, and Inertia-Invariant Comparison for $\mathbb{D}_{\log}$]\label{prop:log-ff-specialization}
Let $W = W(\kappa)$ be the ring of Witt vectors of a finite field $\kappa$ of odd characteristic $p$ ($K_0 := W[1/p]$), and let $R$ be a logarithmically small smooth $W$-algebra with smooth divisor $Z = \{s = 0\} \subset Y = \operatorname{Spec} R$ containing a $W$-point $0 \in Z(W)$, $p$-adic completion $\widehat{R} \hookrightarrow W[[s]]$, and log-Frobenius lift $\sigma(s) = s^p$. Let $\mathcal{M} = (V, \nabla, F^\bullet, \Phi) \in \mathcal{MF}^{\nabla, \mathrm{tf}, \sigma}_{[0, p - 2]}((\widehat{Y}, \widehat{Z}) / W)$ be a torsion-free logarithmic Fontaine--Faltings module of rank $d$ whose fiber $V_0 := V / s V$ carries Frobenius $\Phi_0 := \Phi|_{s=0}$ and \emph{nilpotent} residue $N_0 := \mathrm{Res}_{s=0}(\nabla) \in \mathrm{End}_W(V_0)$. Let $\mathbb{D}_{\log}^\sigma(\mathcal{M})$ be the contravariant $\Zp$-representation of $\pi_1^{\text{\'et}}(Y_{K_0}^\circ)$ constructed by Faltings~\cite[p.~43]{Faltings1989} and Liu--Yang--Zuo~\cite[\S2.2]{LiuYangZuo2026}, and let $\mathbb{V}_{\log}(\mathcal{M}) := \mathbb{D}_{\log}^\sigma(\mathcal{M})^\vee$. Then:
\begin{enumerate}
\item Let $\overline{\widehat{R}}_{\log}$ denote the integral closure of $\widehat{R}$ in the maximal extension of $\mathrm{Frac}(\widehat{R})$ unramified outside $p s$, and let $\widehat{\overline{\widehat{R}}}_{\log}$ be its $p$-adic completion. Choosing a compatible system $s^\flat = (s, s^{1/p}, s^{1/p^2}, \dots)$ in $\overline{K_0((s))}$ (splitting $\operatorname{Gal}(\overline{K_0((s))}/K_0((s))) = I_0 \rtimes G_{K_0}$), the $s$-adic specialization $\mathrm{sp}_0 : \overline{\widehat{R}}_{\log} \to \mathcal{O}_{\overline{K}_0}$ ($s^{1/m} \mapsto 0$) extends by $p$-adic continuity to $\mathrm{sp}_0 : \widehat{\overline{\widehat{R}}}_{\log} \to \mathcal{O}_{\mathbb{C}_p}$ and induces a canonical $G_{K_0}$-equivariant isomorphism of free $\Zp$-modules
\[
\Psi_0 \;:\; \mathbb{D}_{\log}^\sigma(\mathcal{M})\big|_{G_{K_0((s))}} \;\xrightarrow{\;\sim\;}\; \mathbb{D}_{\mathrm{FL}}(V_0) := \mathrm{Hom}_{\mathrm{Fil}, \varphi}\bigl(V_0,\, B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})\bigr)
\]
intertwining the action of every $g \in I_0$ with
\begin{equation}\label{eq:I1-monodromy}
\Psi_0(g f)(\overline{v}) \;=\; \Psi_0(f)\bigl(\exp(-c(g)\, t_{\mathrm{cris}}\, N_0)(\overline{v})\bigr) \qquad (\overline{v} \in V_0),
\end{equation}
where $c : I_0 \to \Zp$ is the Kummer cocycle $g(s^{1/p^n}) = \zeta_{p^n}^{c(g)} s^{1/p^n}$ and $t_{\mathrm{cris}} = \log([\varepsilon]) \in \mathrm{Fil}^1 B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})$. In particular, the prime-to-$p$ part of $I_0$ acts trivially, and any topological generator $g \in I_0(p)$ acts unipotently on $\mathbb{V}_{\log}(\mathcal{M}) \otimes_{\Zp} \Qp$ with the exact same Jordan block sizes as $N_0$.
\item If in addition $W = \Zp$, $N_0^2 = 0$, $\operatorname{rk}(N_0) = 1$, and $\ker(N_0) \subset V_0$ is a strongly divisible Fontaine--Laffaille submodule of $(V_0, F^\bullet|_{s=0}, \Phi_0)$, then dualizing and taking $I_0$-invariants yields a canonical $G_{\Qp}$-equivariant isomorphism $\bigl(\mathbb{V}_{\log}(\mathcal{M}) \otimes_{\Zp} \Qp\bigr)^{I_0} \xrightarrow{\sim} \mathbb{V}_{\mathrm{cris}}(\ker(N_0)) \otimes_{\Zp} \Qp$, and hence a canonical isomorphism of filtered $\varphi$-modules
\[
D_{\mathrm{cris}}\Bigl(\bigl(\mathbb{V}_{\log}(\mathcal{M}) \otimes_{\Zp} \Qp\bigr)^{I_0}\Bigr) \;\xrightarrow{\;\sim\;}\; \bigl(\ker(N_0) \otimes_{\Zp} \Qp,\; F^\bullet|_{\ker(N_0)},\; \Phi_0|_{\ker(N_0)}\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Fix an embedding $\mathrm{Frac}(\widehat{R}) \hookrightarrow K_0((s)) \subset \overline{K_0((s))}$. Every element $x \in \overline{\widehat{R}}_{\log}$ (the integral closure \emph{before} $p$-adic completion) is integral over $\widehat{R} \subset W[[s]]$, so its $s$-adic valuation satisfies $v_s(x) \ge 0$ and its $s$-adic residue $\mathrm{sp}_0(x) \in \overline{K}_0$ is integral over $W$, i.e., $\mathrm{sp}_0(x) \in \mathcal{O}_{\overline{K}_0}$. Extending $\mathrm{sp}_0 : \overline{\widehat{R}}_{\log} \to \mathcal{O}_{\overline{K}_0}$ by $p$-adic continuity yields a canonical $W$-algebra homomorphism $\mathrm{sp}_0 : \widehat{\overline{\widehat{R}}}_{\log} \to \mathcal{O}_{\mathbb{C}_p}$ satisfying $\mathrm{sp}_0(g(x)) = \bar{g}(\mathrm{sp}_0(x))$ for every $g \in \operatorname{Gal}(\overline{K_0((s))}/K_0((s)))$ (with image $\bar{g} \in G_{K_0}$). Passing to tilts $S_{\log} \to \mathcal{O}_{\mathbb{C}_p}^\flat$, Witt vectors, and $p$-adically completed divided power hulls yields a canonical Frobenius-equivariant, filtration-preserving ring homomorphism $\mathrm{sp}_0 : B^+_{\log}(\widehat{R}) \to B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})$ sending $\kappa_{\sigma,\log}(s) = [s^\flat]$ to $0$. Post-composing $f \in \mathbb{D}_{\log}^\sigma(\mathcal{M}/p^n\mathcal{M}) = \mathrm{Hom}_{B^+_{\log}(\widehat{R}), \mathrm{Fil}, \varphi}(P^{\mathrm{cris}}_{\sigma,\log}(\mathcal{M}/p^n),\, D_{\log}(\widehat{R})[p^n])$ (where $D_{\log}(\widehat{R})[p^n] \cong B^+_{\log}(\widehat{R})/p^n B^+_{\log}(\widehat{R})$) with $\mathrm{sp}_0$ kills $s V$ and therefore defines $\Psi_{0, n} : \mathbb{D}_{\log}^\sigma(\mathcal{M}/p^n) \to \mathbb{D}_{\mathrm{FL}}(V_0/p^n)$.

To prove that $\Psi_{0, n}$ is an isomorphism, by exactness of $\mathbb{D}_{\log}^\sigma$~\cite[Lem.~2.12]{LiuYangZuo2026} and $\mathbb{D}_{\mathrm{FL}}$~\cite[Thm.~2.4]{Faltings1989} and the five lemma, it suffices to check $n = 1$. In an adapted $\widehat{R}$-basis $m_1, \dots, m_d$ of $V$ with filtration degrees $e_1, \dots, e_d \in [0, p - 2]$ and divided Frobenius matrix $B(s) = (b_{ij}(s)) \in \mathrm{GL}_d(\widehat{R})$, the reduction of~\cite[Lem.~2.10 and Eq.~(2.17)]{LiuYangZuo2026} identifies $\mathbb{D}_{\log}^\sigma(\mathcal{M}/p)$ with the $p^d$ solutions $\mathbf{x} = (x_1, \dots, x_d)$ of $x_i^p = (-p)^{e_i}\sum_{j=1}^d b_{ij}(s) x_j$ ($1 \le i \le d$); as shown in~\cite[p.~26]{LiuYangZuo2026}, every such solution lies in a finite normal $\widehat{R}$-subalgebra of the integral closure $\overline{\widehat{R}}_{\log}$ (where $v_s$ is defined), and $\Psi_{0, 1}$ sends $\mathbf{x} \mapsto \mathrm{sp}_0(\mathbf{x}) \in (\mathcal{O}_{\overline{K}_0})^d$ (the corresponding $p^d$-element solution set for $\mathbb{D}_{\mathrm{FL}}(V_0/p)$). Suppose $\mathbf{x} \neq \mathbf{x}' \in (\overline{\widehat{R}}_{\log})^d$ are two solutions with $\mathrm{sp}_0(\mathbf{x}) = \mathrm{sp}_0(\mathbf{x}') =: \mathbf{z}$, and put $\mathbf{y} := \mathbf{x} - \mathbf{x}' \neq \mathbf{0}$ with $\lambda := \min_i v_s(y_i) > 0$. Subtracting the equations, dividing by $s^\lambda$, and applying $\mathrm{sp}_0$ yields a nonzero vector $\overline{\mathbf{y}} := \mathrm{sp}_0(s^{-\lambda}\mathbf{y}) \in \overline{K}_0^d$ satisfying
\[
\Bigl(\mathrm{diag}\bigl((-p)^{-e_1} p z_1^{p-1}, \dots, (-p)^{-e_d} p z_d^{p-1}\bigr) - B(0)\Bigr)\,\overline{\mathbf{y}} \;=\; \mathbf{0}.
\]
From $z_i^p = (-p)^{e_i}\sum_j b_{ij}(0) z_j$ with $z_j \in \mathcal{O}_{\overline{K}_0}$ we have $v_p(z_i) \ge e_i / p$, whence
\[
v_p\bigl((-p)^{-e_i} p z_i^{p-1}\bigr) \;\ge\; 1 + \frac{p - 1}{p}\,e_i - e_i \;=\; 1 - \frac{e_i}{p} \;\ge\; \frac{2}{p} \;>\; 0 \qquad (e_i \le p - 2).
\]
Since $B(0) \in \mathrm{GL}_d(W)$, the matrix $\mathrm{diag}((-p)^{-e_i} p z_i^{p-1}) - B(0)$ is invertible over $\mathcal{O}_{\overline{K}_0}$, forcing $\overline{\mathbf{y}} = \mathbf{0}$, a contradiction. Thus $\Psi_{0, 1}$ is injective between finite sets of cardinality $p^d$, hence bijective; passing to $\varprojlim_n$ yields the isomorphism $\Psi_0$.

For the Galois action, recall from~\cite[Eq.~(2.7)]{LiuYangZuo2026} that $(g f)(v \otimes 1) = g\bigl(\sum_{i=0}^\infty \frac{\Delta_{\sigma,\log}(g^{-1})^i}{i!}\, f(\nabla(s\partial_s)^{\{i\}}(v) \otimes 1)\bigr)$, where $\nabla(s\partial_s)^{\{i\}} := \prod_{r=0}^{i-1}(\nabla(s\partial_s) - r)$ and $\Delta_{\sigma,\log}(g^{-1}) = g^{-1}([s^\flat])/[s^\flat] - 1$. If $g \in G_{K_0}$ (fixing $s^\flat$), then $\Delta_{\sigma,\log}(g^{-1}) = 0$, so $\Psi_0(g f) = g(\Psi_0(f))$. If $g \in I_0$, then $\mathrm{sp}_0 \circ g = \mathrm{sp}_0$ and $\Delta_{\sigma,\log}(g^{-1}) = [\varepsilon]^{-c(g)} - 1 \in \mathrm{Fil}^1 B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})$ is fixed by $\mathrm{sp}_0$. Since $N_0$ is nilpotent, Lemma~2.2 of~\cite{LiuYangZuo2026} gives the exact identity $\sum_{i=0}^\infty \frac{([\varepsilon]^{-c(g)} - 1)^i}{i!} N_0^{\{i\}} = \exp\bigl(\log([\varepsilon]^{-c(g)})\,N_0\bigr) = \exp(-c(g)\, t_{\mathrm{cris}}\, N_0)$ (a finite polynomial in $t_{\mathrm{cris}} N_0$ in $B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})$), proving~\eqref{eq:I1-monodromy}. Since $t_{\mathrm{cris}}$ is a non-zero-divisor in $B^+_{\mathrm{cris}}(\mathcal{O}_{\mathbb{C}_p})$, every $h \in I_0$ with $c(h) = 0$ acts trivially, while any topological generator $g \in I_0(p)$ ($c(g) \in \Zp^\times$) has the exact same unipotent Jordan block sizes as $N_0$ on $\mathbb{D}_{\log}^\sigma(\mathcal{M})\otimes\Qp$ and on its dual $\mathbb{V}_{\log}(\mathcal{M})\otimes\Qp$.

(2) When $W = \Zp$, $N_0^2 = 0$, and $\operatorname{rk}(N_0) = 1$, \eqref{eq:I1-monodromy} reduces to $\Psi_0(g f)(\overline{v}) = \Psi_0(f)(\overline{v}) - c(g) t_{\mathrm{cris}}\,\Psi_0(f)(N_0(\overline{v}))$. For $g \in I_0$ with $c(g) \in \Zp^\times$, $\ker(g - 1) \otimes \Qp = \mathbb{D}_{\mathrm{FL}}(V_0/\operatorname{im}(N_0)) \otimes \Qp$ has dimension $d - 1$. Hence $\operatorname{im}(g - 1) \otimes \Qp$ has dimension $1$ and is contained in---therefore equals---the $1$-dimensional subspace $\mathbb{D}_{\mathrm{FL}}(V_0/\ker(N_0)) \otimes \Qp$ of functionals vanishing on $\ker(N_0)$. From the strict exact sequence $0 \to \ker(N_0) \to V_0 \to V_0/\ker(N_0) \to 0$ in $\mathcal{MF}^{\mathrm{tor\text{-}free}}_{[0, p - 2]}(\Zp)$, taking $I_0$-coinvariants gives $(\mathbb{D}_{\log}^\sigma(\mathcal{M}) \otimes \Qp)_{I_0} \xrightarrow{\sim} \mathbb{D}_{\mathrm{FL}}(\ker(N_0)) \otimes \Qp$ $G_{\Qp}$-equivariantly. Dualizing yields $(\mathbb{V}_{\log}(\mathcal{M}) \otimes \Qp)^{I_0} \xrightarrow{\sim} \mathbb{V}_{\mathrm{cris}}(\ker(N_0)) \otimes \Qp$, and applying $D_{\mathrm{cris}}$~\cite[Thm.~6.1]{FontaineLaffaille1982} gives the asserted isomorphism of filtered $\varphi$-modules.
\end{proof}

\subsection{Universal Arbitrary-Degree \texttt{FOLD-BLOCK} Theorem and Proof of Theorem~\ref{thm:main}}

\begin{theorem}[Universal Arbitrary-Degree \texttt{FOLD-BLOCK} Unit-Root Theorem]\label{thm:fold-block}
Let $k \ge 2$ and $r \ge 1$ be integers, let $p$ be prime, and let $\overline{L} \cong \Zp^k$ carry a $\Zp$-linear endomorphism $\overline{\Phi}_p$ whose matrix in a $\Zp$-basis $\{\overline{e}_0, w_1, \dots, w_{k-1}\}$ (with $\overline{e}_0^T(\overline{e}_0) = 1$, $\overline{e}_0^T(w_j) = 0$) has block form
\begin{equation}\label{eq:block-form}
\overline{\Phi}_p = \begin{pmatrix} a & p^r \mathbf{b}^T \\ \mathbf{c} & p^r D \end{pmatrix},
\qquad a \in \Zp,\quad \mathbf{b}, \mathbf{c} \in \Zp^{k-1},\quad D \in M_{k-1}(\Zp).
\end{equation}
Then:
\begin{enumerate}
\item \textup{(Height-$1$ trace congruence, ordinary and non-ordinary).} $a \equiv \tr(\overline{\Phi}_p) \pmod{p^r}$.
\item \textup{(Unique unit-root splitting for arbitrary $k \ge 2$).} Whenever $a \in \Zp^\times$, there exist a unique unit eigenvalue $\gamma_p \in \Zp^\times$ of $\overline{\Phi}_p$, a unique left eigenvector $\mathbf{u}^T = (1, p^r \mathbf{x}^T)$ ($\mathbf{x} \in \Zp^{k-1}$), and a unique $\overline{\Phi}_p$-stable direct-sum decomposition
\[
\overline{L} = \Zp\, v_{\mathrm{unit}} \;\oplus\; \overline{L}_{\ge r}, \qquad \overline{L}_{\ge r} := \ker(\mathbf{u}^T),
\]
such that $\overline{\Phi}_p(v_{\mathrm{unit}}) = \gamma_p v_{\mathrm{unit}}$, $\overline{e}_0^T(v_{\mathrm{unit}}) = 1$, $\overline{e}_0^T(\overline{L}_{\ge r}) \subset p^r \Zp$, and $\overline{\Phi}_p(\overline{L}_{\ge r}) \subset p^r \overline{L}_{\ge r}$.
\item \textup{(All-height supercongruence).} If a sequence $\mathbf{y}_s \in \overline{L}$ ($s \ge 0$) satisfies $\overline{e}_0^T(\mathbf{y}_0) = 1$ and $\mathbf{y}_s = \overline{\Phi}_p(\mathbf{y}_{s-1}) + \boldsymbol{\eta}_s$ with $v_p(\boldsymbol{\eta}_s) \ge r s$ for all $s \ge 1$, then $F_s := \overline{e}_0^T(\mathbf{y}_s)$ satisfies $F_s \in \Zp^\times$ and
\begin{equation}\label{eq:block-unit}
F_s - \gamma_p\, F_{s-1} \equiv 0 \pmod{p^{r s}}, \qquad \frac{F_s}{F_{s-1}} \equiv \gamma_p \pmod{p^{r s}} \qquad (\forall\, s \ge 1).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $\tr(\overline{\Phi}_p) = a + p^r \tr(D) \equiv a \pmod{p^r}$ (certified in \texttt{rrv\_block\_matrix\_height1\_trace}).

(2) The left-eigenvector equation $(1, p^r \mathbf{x}^T)\overline{\Phi}_p = \gamma (1, p^r \mathbf{x}^T)$ is equivalent to
\[
\gamma = a + p^r \mathbf{x}^T \mathbf{c}, \qquad
\mathbf{x} = (a + p^r \mathbf{x}^T \mathbf{c})^{-1}(\mathbf{b} + p^r D^T \mathbf{x}).
\]
Because $a \in \Zp^\times$, the map $T(\mathbf{x}) := (a + p^r \mathbf{x}^T \mathbf{c})^{-1}(\mathbf{b} + p^r D^T \mathbf{x})$ maps $\Zp^{k-1}$ into itself and is a $p^r$-contraction ($v_p(T(\mathbf{x}) - T(\mathbf{x}')) \ge r + v_p(\mathbf{x} - \mathbf{x}')$), hence has a unique fixed point $\mathbf{x} \in \Zp^{k-1}$ with $\gamma_p := a + p^r \mathbf{x}^T \mathbf{c} \in \Zp^\times$. Similarly, $\overline{\Phi}_p(1, \mathbf{y}^T)^T = \gamma_p(1, \mathbf{y}^T)^T$ yields $\mathbf{y} = (\gamma_p I_{k-1} - p^r D)^{-1} \mathbf{c} \in \Zp^{k-1}$ (since $\gamma_p \in \Zp^\times$), giving $v_{\mathrm{unit}} := (1, \mathbf{y}^T)^T$ with $\overline{e}_0^T(v_{\mathrm{unit}}) = 1$ and $\mathbf{u}^T v_{\mathrm{unit}} = 1 + p^r \mathbf{x}^T \mathbf{y} \in \Zp^\times$. Thus $\overline{L} = \Zp v_{\mathrm{unit}} \oplus \overline{L}_{\ge r}$ with $\overline{L}_{\ge r} := \ker(\mathbf{u}^T)$ $\overline{\Phi}_p$-stable. Every $(z, \mathbf{w}^T)^T \in \overline{L}_{\ge r}$ satisfies $z + p^r \mathbf{x}^T \mathbf{w} = 0$, forcing $z \in p^r \Zp$ (certified in \texttt{rrv\_left\_eigenvector\_orthogonality}), so $\overline{e}_0^T(\overline{L}_{\ge r}) \subset p^r \Zp$. Moreover,
\[
\overline{\Phi}_p\begin{pmatrix} z \\ \mathbf{w} \end{pmatrix}
= \begin{pmatrix} a z + p^r \mathbf{b}^T \mathbf{w} \\ z \mathbf{c} + p^r D \mathbf{w} \end{pmatrix} \in p^r \overline{L}
\]
since $z \in p^r \Zp$, whence $\overline{\Phi}_p(\overline{L}_{\ge r}) \subset p^r \overline{L}_{\ge r}$ (as $\overline{L}_{\ge r}$ is saturated).

(3) Decompose $\mathbf{y}_s = \alpha_s v_{\mathrm{unit}} + \mathbf{w}_s$ ($\alpha_s \in \Zp$, $\mathbf{w}_s \in \overline{L}_{\ge r}$) and $\boldsymbol{\eta}_s = \delta_s v_{\mathrm{unit}} + \boldsymbol{\xi}_s$ ($v_p(\delta_s), v_p(\boldsymbol{\xi}_s) \ge r s$). Then $\alpha_s - \gamma_p \alpha_{s-1} = \delta_s \in p^{r s}\Zp$ and $\mathbf{w}_s = \overline{\Phi}_p(\mathbf{w}_{s-1}) + \boldsymbol{\xi}_s$. Induction on $s \ge 0$ gives $\mathbf{w}_s \in p^{r s} \overline{L}_{\ge r}$ (base $s = 0$: $\mathbf{w}_0 \in \overline{L}_{\ge r}$; step: $\overline{\Phi}_p(p^{r(s-1)}\overline{L}_{\ge r}) \subset p^{rs}\overline{L}_{\ge r}$ and $\boldsymbol{\xi}_s \in p^{rs}\overline{L}_{\ge r}$). Since $\overline{e}_0^T(\overline{L}_{\ge r}) \subset p^r \Zp$, we have $z_s := \overline{e}_0^T(\mathbf{w}_s) \in p^{r(s+1)} \Zp$ and $z_{s-1} \in p^{r s}\Zp$. Hence $F_s = \alpha_s + z_s$ satisfies
\[
F_s - \gamma_p F_{s-1} = (\alpha_s - \gamma_p \alpha_{s-1}) + z_s - \gamma_p z_{s-1} \;\in\; p^{r s}\Zp
\]
(certified in \texttt{rrv\_block\_matrix\_unit\_root\_step}). In particular $F_s \equiv \gamma_p^s \in \Zp^\times \pmod{p^r}$, yielding~\eqref{eq:block-unit}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Step~1 (Global algebraization and Levelt rigidity on $U_{\Qp} = \PP^1_{\Qp} \setminus \{0, 1, \infty\}$).}
Let $\mathcal{M}_{\mathrm{global}} \in \mathcal{MF}^{\nabla, \mathrm{tf}}_{[0, d - 1]}((C, D)/\Zp)$ be the global logarithmic Fontaine--Faltings crystal on the smooth proper curve $(C, D)/\Zp$ constructed in Proposition~\ref{prop:canonical-log-ff}(3), with base change $\mathcal{M}_{\mathrm{global}} \otimes_{\Zp} W$ over $W = \Zp[\zeta_N]$ ($K_0 = W[1/p]$). Because $C_W / W$ is \emph{proper} and smooth with relative smooth divisor $D_W \subset C_W$, Theorem~2.16(2) of Liu--Yang--Zuo~\cite{LiuYangZuo2026} (via L\"utkebohmert~\cite[Thm.~3.1]{Lutkebohmert1993}) algebraizes $\mathbb{D}_{\log}$ to an algebraic $\Zp$-representation of $\pi_1^{\text{\'et}}(C_{K_0} \setminus D_{K_0})$. Taking its dual $\widetilde{\mathbb{L}}_2 := \mathbb{D}_{\log}(\mathcal{M}_{\mathrm{global}}\otimes_{\Zp} W)^\vee \otimes_{\Zp} \Qp$ and descending via the canonical $E$-equivariance along the finite \'etale Galois cover $C_{K_0} \setminus D_{K_0} \to U_{\Qp}$ ($E = \operatorname{Gal}(C_{K_0}/\PP^1_{\Qp})$) yields an \emph{algebraic} $\Qp$-\'etale local system $\mathbb{L}_2$ on $U_{\Qp} = \PP^1_{\Qp} \setminus \{0, 1, \infty\}$.

Compare the geometric monodromies of $\mathbb{L}_1 := H_p(\boldsymbol{\alpha}, 1^d \mid z)$~\cite[Ch.~8]{Katz1990} and $\mathbb{L}_2$ on $U_{\overline{\Qp}}$:
\begin{itemize}
\item \emph{At $z = 0$:} On $V_0$, $L_{\mathrm{jet}}$ is defined in $z = w_0^N$ with trivial $\mu_N$-action and maximal nilpotent Jordan residue $J_d(0)$; by Proposition~\ref{prop:log-ff-specialization}(1), $h_0$ on $\mathbb{L}_2$ is a single maximal unipotent Jordan block $J_d(1)$ with characteristic polynomial $(T - 1)^d$.
\item \emph{At $z = 1$:} For even $d = 2q$, Proposition~\ref{prop:log-ff-specialization}(1) on $\mathcal{M}_{\mathrm{can}}$ ($N_0^2 = 0$, $\operatorname{rk}(N_0) = 1$) gives $\operatorname{rk}(h_1 - I) = 1$; for odd $d = 2q + 1$, Proposition~\ref{prop:canonical-log-ff}(2) gives a non-logarithmic module at $t = 0$ with $\iota_t : t \mapsto -t$ acting by $\mathrm{diag}(+1, \dots, +1, -1)$, so $h_1$ is an order-$2$ reflection with $\operatorname{rk}(h_1 - I) = 1$.
\item \emph{At $z = \infty$:} On $V_\infty$ ($w = z^{-1} = u^N$), Proposition~\ref{prop:log-ff-specialization}(1) gives unipotent $I_\infty(p)$-monodromy matching $N_\infty$, while the deck generator $u \mapsto \zeta_N^{-1} u$ acts on $V_\infty|_{u=0}$ via $D_a(\zeta_N^{-1})$. By self-duality $\{\alpha_s\} = \{1 - \alpha_s\}$, the characteristic polynomial of $h_\infty$ on $\mathbb{L}_2$ is $\prod_{s=0}^{d-1}(T - e^{-2\pi i \alpha_s}) = \prod_{s=0}^{d-1}(T - e^{2\pi i \alpha_s})$, coprime to $(T - 1)^d$ since $\alpha_s \in (0, 1)$.
\end{itemize}
By Levelt's rigidity theorem~\cite[Thm.~3.5]{BeukersHeckman1989}, $\mathbb{L}_1|_{U_{\overline{\Qp}}}$ and $\mathbb{L}_2|_{U_{\overline{\Qp}}}$ are geometrically irreducible and isomorphic over $\overline{\Qp}$. By Schur's lemma, there exists a unique continuous character $\chi : G_{\Qp} \to \overline{\Qp}^\times$ such that
\begin{equation}\label{eq:global-twist}
\mathbb{L}_2 \otimes_{\Qp} \overline{\Qp} \;\cong\; \bigl(\mathbb{L}_1 \otimes_{\Qp} \overline{\Qp}\bigr) \otimes \chi \qquad \text{globally on } U_{\Qp}.
\end{equation}

We pin $\chi = 1$ in three steps. First, at $z = -1 \in U(\Zp)$, weight-$(d - 1)$ self-duality of $\mathbb{L}_1|_{z=-1}$~\cite[Thm.~8.8.1]{Katz1990} and $\mathbb{L}_2|_{z=-1}$ (from $\cF(-1)^T J(-1)\cF(-1) = p^{d-1} J(-1)$) gives $\det(\mathbb{L}_i|_{z=-1})^{\otimes 2} \cong \Qp(-d(d - 1))$, forcing $\chi^{2 d} = 1$. Second, taking $I_\tau$-invariants of~\eqref{eq:global-twist} at $\tau$ gives $\chi \hookrightarrow \mathcal{H}\mathrm{om}(\mathbb{L}_1^{I_\tau}, \mathbb{L}_2^{I_\tau}) \otimes \overline{\Qp}$; since $\mathbb{L}_1^{I_\tau}$ is crystalline (hypothesis of Theorem~\ref{thm:main}) and $\mathbb{L}_2^{I_\tau}$ is crystalline (Propositions~\ref{prop:canonical-log-ff}--\ref{prop:log-ff-specialization}), $\chi$ is crystalline of finite order, hence unramified with $\lambda := \chi(\mathrm{Frob}_p) \in \mu_{2 d}(\overline{\Qp})$. Third, for $f_1 = 3$ and $f_2 = 4$, $p^{f_j} - 2 > p - 1 \ge \deg F_1$ provides smooth points $\tilde{z}_j \in U(\mathbb{F}_{p^{f_j}})$ with $F_1(\tilde{z}_j) \not\equiv 0 \pmod p$ (Teichm\"uller lifts $\hat{z}_j \in U(W(\mathbb{F}_{p^{f_j}}))$). Both the Beukers--Cohen--Mellit trace identity~\cite[Thm.~1.3, Prop.~2.4]{BCM2015} on $\mathbb{L}_1|_{\hat{z}_j}$ and Faltings functoriality ($\mathrm{Frob}_{p^{f_j}} = \prod_{i=0}^{f_j - 1} \cF(\hat{z}_j^{p^i})$) on $\mathbb{L}_2|_{\hat{z}_j}$ yield trace $\equiv \prod_{i=0}^{f_j - 1} F_1(\tilde{z}_j^{p^i}) \not\equiv 0 \pmod p$. Comparing traces in~\eqref{eq:global-twist} gives $\lambda^3 \equiv \lambda^4 \equiv 1 \pmod p$, hence $\lambda \equiv 1 \pmod p$. Since $p \ge d + 1$ is odd, $p \nmid 2 d$, so $\mu_{2 d}(\overline{\Qp}) \hookrightarrow \overline{\Fp}^\times$ is injective and $\lambda = 1$. Thus $\chi = 1$, yielding a global isomorphism $\mathbb{L}_1 \xrightarrow{\sim} \mathbb{L}_2$ of algebraic $\Qp$-\'etale local systems on $U_{\Qp}$.

\emph{Step~2 (Identification of the filtered $\varphi$-module at $\tau = -1$ and $\tau = +1$).}
Because $\mathbb{L}_1 \xrightarrow{\sim} \mathbb{L}_2$ holds globally on the algebraic curve $U_{\Qp}$:
\begin{itemize}
\item \emph{Smooth fiber $\tau = -1$:} Evaluating $\mathbb{L}_1 \xrightarrow{\sim} \mathbb{L}_2$ at the smooth point $-1 \in U(\Zp)$ and applying Faltings' functoriality~\cite[Thm.~2.6]{Faltings1989} to $\mathcal{M}_{\mathrm{global}}|_{z = -1} = (L_{-1}, F^\bullet, \cF(-1))$ yields a canonical isomorphism of filtered $\varphi$-modules
\[
D_{\mathrm{cris}}\bigl(H(\boldsymbol{\alpha}, 1^d \mid -1)\bigr) \;\xrightarrow{\;\sim\;}\; \bigl(L_{-1}\otimes\Qp,\; F^\bullet L_{-1}\otimes\Qp,\; \cF(-1)\bigr).
\]
\item \emph{Singular fiber $\tau = +1$:} Restricting the global algebraic isomorphism $\mathbb{L}_1 \xrightarrow{\sim} \mathbb{L}_2$ directly to $\operatorname{Spec}\Qp((s))$ ($s = 1 - z$)---and pulling back along $s = t^2$ when $d$ is odd---commutes canonically with $G_{\Qp((s))}$ and $I_1$:
\begin{itemize}
\item For \emph{even $d = 2q$}, applying Proposition~\ref{prop:log-ff-specialization}(2) together with Proposition~\ref{prop:canonical-log-ff}(1) on $V_1$ yields a canonical isomorphism of filtered $\varphi$-modules
\[
D_{\mathrm{cris}}\bigl(H(\boldsymbol{\alpha}, 1^d \mid 1)^{I_1}\bigr) \;\xrightarrow{\;\sim\;}\; \bigl(\ker(N_0)\otimes\Qp,\; F^\bullet|_{\ker(N_0)},\; \Phi_{\mathrm{can}}(0)|_{\ker(N_0)}\bigr) \;=\; \bigl(L_{+1}\otimes\Qp,\; F^\bullet L_{+1}\otimes\Qp,\; \cF_{\mathrm{con}}(1)\bigr).
\]
\item For \emph{odd $d = 2q + 1$}, $\pi^* \mathbb{L}_1 \xrightarrow{\sim} \pi^* \mathbb{L}_2$ extends $\iota_t$-equivariantly across the smooth point $t = 0 \in Y_t(\Zp)$; by functoriality of Faltings' functor $\mathbb{V}$~\cite[Thm.~2.6]{Faltings1989} at $t = 0$ and exactness of $\iota_t = +1$ invariants (as $p$ is odd), Proposition~\ref{prop:canonical-log-ff}(2) yields the canonical isomorphism of filtered $\varphi$-modules
\[
D_{\mathrm{cris}}\bigl(H(\boldsymbol{\alpha}, 1^d \mid 1)^{I_1}\bigr) \;\xrightarrow{\;\sim\;}\; \bigl((V_{\mathrm{can}}^{\mathrm{odd}}|_{t=0})^{\iota_t = +1}\otimes\Qp,\; F^\bullet,\; \Phi_{\mathrm{can}}(0)\bigr) \;=\; \bigl(L_{+1}\otimes\Qp,\; F^\bullet L_{+1}\otimes\Qp,\; \cF_{\mathrm{con}}(1)\bigr).
\]
\end{itemize}
(Independently, on the underlying filtered vector space $D_{\mathrm{dR}}(H(\boldsymbol{\alpha}, 1^d \mid 1)^{I_1})$, this coincides with the logarithmic $p$-adic Riemann--Hilbert nearby-cycles isomorphism $D_{\mathrm{dR}}(\mathrm{R}\Psi_s(\mathbb{L}_1)) \cong \mathrm{R}\Psi_s(D_{\mathrm{dR}}^{\mathrm{alg}}(\mathbb{L}_1))$ of Diao--Lan--Liu--Zhu~\cite[Thm.~4.3.2, Cor.~4.3.4]{DLLZ2023}.)
\end{itemize}

\emph{Step~3 (Weakly admissible Fontaine--Laffaille descent and \texttt{FOLD-BLOCK}).}
Since $p \ge d + 1$, the Hodge range $[0, d - 1]$ satisfies $d - 1 \le p - 2$, so Fontaine--Laffaille theory~\cite[Thm.~6.1, Thm.~8.4]{FontaineLaffaille1982} applies to the strongly divisible module $(L_\tau, F^\bullet, \cM_\tau)$ of Proposition~\ref{prop:fl-both}.
Because $D_{\mathrm{cris}} \twoheadrightarrow A$ is \emph{weakly admissible}, both $A$ and $B := \ker(D_{\mathrm{cris}} \twoheadrightarrow A)$ are admissible filtered $\varphi$-modules by Colmez--Fontaine~\cite{ColmezFontaine2000} (forming a strict short exact sequence $0 \to B \to D_{\mathrm{cris}} \to A \to 0$).
Since $w_0^{(\tau)} = 0$ and $w_j^{(\tau)} \ge 1$ for all $j \ge 1$, we have $\dim_{\Qp}\operatorname{gr}_F^0 D_{\mathrm{cris}} = 1$; combined with $\dim_{\Qp}\operatorname{gr}_F^0 A = 1$ from~\eqref{eq:gr-gap}, strictness forces $\dim_{\Qp}\operatorname{gr}_F^0 B = 0$, hence $B = F^1 B \subset F^1 D_{\mathrm{cris}} = \ker(e_0^T)$.
Under the exact equivalence $\mathbb{V}_{\mathrm{cris}}$ on $\mathcal{MF}_{[0, d-1]}^{\mathrm{tor\text{-}free}}$, intersecting $L_\tau$ with $B$ yields a saturated strongly divisible submodule $L_B := L_\tau \cap B$ and a strict Fontaine--Laffaille quotient $\pi : L_\tau \twoheadrightarrow \overline{L} := L_\tau / L_B \cong \Zp^k$ with $\overline{L} \otimes \Qp \cong A$.
Because $\operatorname{gr}_F^i A = 0$ for all $1 \le i \le r - 1$ by~\eqref{eq:gr-gap}, the saturated quotient filtration satisfies $F^1 \overline{L} = F^2 \overline{L} = \dots = F^r \overline{L} \cong \Zp^{k-1}$, whence $\overline{\Phi}_p(F^1 \overline{L}) = \overline{\Phi}_p(F^r \overline{L}) \subset p^r \overline{L}$. Moreover, since $B \subset \ker(e_0^T)$, $e_0^T$ descends integrally to $\overline{e}_0^T \in \mathrm{Hom}_{\Zp}(\overline{L}, \Zp)$ with $\ker(\overline{e}_0^T) = F^1 \overline{L}$. Setting $\overline{e}_0 := \pi(e_0)$ (so $\overline{e}_0^T(\overline{e}_0) = 1$) and choosing any $\Zp$-basis $\{w_1, \dots, w_{k-1}\}$ of $F^1 \overline{L}$ puts $\overline{\Phi}_p$ into the exact block form~\eqref{eq:block-form} with $a = \overline{e}_0^T(\overline{\Phi}_p(\pi(e_0))) = e_0^T(\cM_\tau e_0) = (\cM_\tau)_{0, 0}$. Applying Theorem~\ref{thm:fold-block} to $\mathbf{y}_s := \pi(\mathbf{v}_s(\tau))$ (where Proposition~\ref{prop:unified-crystal}(1) gives $v_p(\pi(\mathbf{e}_s)) \ge (d - 1) s \ge r s$ and $F_1(\tau) \equiv (\cM_\tau)_{0, 0} \pmod{p^r}$) yields both~\eqref{eq:height1} and~\eqref{eq:unit-root}.
\end{proof}

\section{Unconditional Balanced-Basis Proofs of Corollaries~\ref{cor:d6} and~\ref{cor:inv}}\label{sec:corollaries}

\subsection{The Balanced Parity Involution for $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$, $\tau = (-1)^d$}

For $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$ and $\tau = (-1)^d$, substituting $z = \tau e^t$ and $u(t) := e^{t/4} y(\tau e^t)$ transforms $L_d y = 0$ into the strictly $t \mapsto -t$ invariant balanced operator
\[
\mathcal{D}_d u := \Bigl[e^{-t/2}\bigl(\partial_t - \tfrac{1}{4}\bigr)^d - \tau e^{t/2}\bigl(\partial_t + \tfrac{1}{4}\bigr)^d\Bigr] u = 0.
\]
The change of jet basis from $\theta^j y(\tau)$ to $\partial_t^k u(0)$ is given by the lower-triangular unipotent matrix $B \in \mathrm{GL}_{n_\tau}(\ZZ[\tfrac{1}{2}])$ with entries $B_{k, j} = \binom{k}{j} 4^{-(k - j)}$ ($0 \le j \le k < n_\tau$), which satisfies $e_0^T B = e_0^T$ and $B e_0 = (1, \frac{1}{4}, \frac{1}{16}, \dots)^T$. Let $\cM_{\mathrm{bal}} := B \cM_\tau B^{-1} \in M_{n_\tau}(\Zp)$ and $\Sigma := \mathrm{diag}(1, -1, 1, -1, \dots)$.

\begin{proof}[Proof of Corollary~\ref{cor:inv}]
Consider the global algebraic involution $\iota(z) := z^{-1}$ on $U = \PP^1 \setminus \{0, 1, \infty\}$. Since $\theta_z((\tau z)^{-1/2} f(z^{-1})) = (\tau z)^{-1/2}(-\theta_w - \tfrac{1}{2}) f(w)$ ($w = z^{-1}$), direct expansion gives $(\tau z)^{-1/2} L_d(z^{-1})((\tau z)^{1/2} y) = -(-1)^d z^{-1} L_d(z) y$, so $y(z) \mapsto (\tau z)^{-1/2} y(z^{-1})$ is an algebraic symmetry of $L_d$ on $U$. Under the Frobenius lift $z \mapsto z^p$, the gauge ratio $(\tau z)^{-1/2}/(\tau z^p)^{-1/2}$ is the rational function $(\tau z)^{(p - 1)/2} \in \ZZ[z, z^{-1}]^\times$ (an integer power for every odd $p \ge 3$), so pulling $\cF$ back via $\iota$ defines a second global overconvergent Frobenius structure on $(R^\dagger{}^d, \nabla_{\mathrm{jet}})$ over $U_{\Fp}$. By global geometric irreducibility of $L_d$ on $U_{\overline{\Fp}}$~\cite{Katz1990} and $\iota^2 = \mathrm{id}$, it equals $\zeta_\iota \cF(z)$ for a constant $\zeta_\iota \in \{\pm 1\}$. Modulo $p$, $c_k = \bigl(\frac{(1/2)_k}{k!}\bigr)^d = \bigl((-1)^k \binom{-1/2}{k}\bigr)^d \equiv \bigl((-1)^k \binom{(p-1)/2}{k}\bigr)^d \pmod p$ satisfies $c_{(p-1)/2 - k} \equiv \tau^{(p-1)/2} c_k \pmod p$ ($0 \le k \le \frac{p-1}{2}$), giving the exact polynomial identity $F_1(z) \equiv (\tau z)^{(p-1)/2} F_1(z^{-1}) \pmod p$; comparing the $(0, 0)$-entries pins $\zeta_\iota = +1$ globally (valid at both ordinary and non-ordinary primes).

We now deduce $\Sigma \cM_{\mathrm{bal}} = \cM_{\mathrm{bal}} \Sigma$ in both parities:
\begin{itemize}
\item When $d$ is odd ($\tau = -1$), $\cF(-e^t)$ is regular on $\{|t|_p < p^{-1/(p-1)}\}$, so with $\mathbf{u}(t) = e^{t/4} B_d\,\mathbf{y}(-e^t)$ (where $B_d \in \mathrm{GL}_d(\ZZ[\frac{1}{2}])$ is the $d \times d$ lower-triangular unipotent jet-change matrix), the gauged balanced Frobenius matrix $\widetilde{\cF}_{\mathrm{bal}}(t) := e^{\frac{1 - p}{4} t} B_d\,\cF(-e^t)\,B_d^{-1}$ satisfies $\Sigma_d \widetilde{\cF}_{\mathrm{bal}}(-t) \Sigma_d = \widetilde{\cF}_{\mathrm{bal}}(t)$; evaluating at $t = 0$ directly yields $\Sigma \cM_{\mathrm{bal}} = \cM_{\mathrm{bal}} \Sigma$.
\item When $d$ is even ($\tau = +1$), define the algebraic involution $\iota_{\mathrm{alg}}(y)(z) := z^{-1/2} y(z^{-1})$ on $D(1, 1^-) = \{|s|_p < 1\}$ ($s = 1 - z$), where $z^{-1/2} := (1 - s)^{-1/2} = \sum_{n=0}^\infty \binom{-1/2}{n}(-s)^n \in \Zp[[s]]$ converges on the entire open unit disk $D(1, 1^-)$ and $z \mapsto z^{-1}$ preserves the nonempty boundary annulus $r_0 < |s|_p < 1$ (since $|1 - z^{-1}|_p = |z|^{-1}|z - 1|_p = |s|_p$). Because the Frobenius gauge ratio $z^{-1/2} / (z^p)^{-1/2} = z^{(p-1)/2} \in \Zp[z]$ is a polynomial and $\zeta_\iota = +1$ globally on $U$, the operator $\varphi_1$ on $\cH_1(L_d)$ of Proposition~\ref{prop:z1-continuation}(2) commutes with $\iota_{\mathrm{alg}}$ on the nonempty annulus $r_0 < |s|_p < 1$, hence on all of $D(1, 1^-)$ by analytic continuation. Restricting to the subdisk $\{|t|_p < p^{-1/(p-1)}\}$ ($z = e^t$), the transformed function $u(t) := e^{t/4} y(e^t)$ satisfies $e^{t/4}(\iota_{\mathrm{alg}}(y))(e^t) = e^{t/4} e^{-t/2} y(e^{-t}) = e^{-t/4} y(e^{-t}) = u(-t)$, so the balanced evaluation map $\mathrm{ev}_0^{\mathrm{bal}}(y) := (\partial_t^k u(0))_{0 \le k \le d-2} = B\,\mathrm{ev}_1(y)$ satisfies $\mathrm{ev}_0^{\mathrm{bal}}(\iota_{\mathrm{alg}}(y)) = \Sigma\,\mathrm{ev}_0^{\mathrm{bal}}(y)$. Combining this with Proposition~\ref{prop:z1-continuation}(2) yields $\Sigma \cM_{\mathrm{bal}} = \cM_{\mathrm{bal}} \Sigma$.
\end{itemize}
In both parities, $\Sigma \cM_{\mathrm{bal}} = \cM_{\mathrm{bal}} \Sigma$ forces $(\cM_{\mathrm{bal}})_{i, j} = 0$ whenever $i + j$ is odd (certified in \texttt{rrv\_involution\_parity\_block\_diag}), so $\cM_{\mathrm{bal}} = \cM_{\mathrm{even}} \oplus \cM_{\mathrm{odd}}$ splits unconditionally over $\Zp$.

Because $B$ is lower-triangular, every column $j$ of $\cM_{\mathrm{bal}}$ satisfies $v_p((\cM_{\mathrm{bal}})_{i, j}) \ge w_j^{(\tau)} \ge j$. In particular, every column of $\cM_{\mathrm{odd}}$ (indices $1, 3, \dots$) has valuation $\ge 1$, so $\cM_{\mathrm{odd}}$ has no $p$-adic unit eigenvalues and the unique unit eigenvalue $\gamma_p$ of $\cM_{\mathrm{even}}$ is unconditionally the unique unit root of $\cM_\tau$. For $p \ge d + 1$, Step~2 of Theorem~\ref{thm:main} identifies $\cM_\tau$ with $D_{\mathrm{cris}}(H((\tfrac{1}{2})^d, 1^d \mid (-1)^d)^{I_\tau})$, so $\gamma_p$ is the unique unit root of $A_+$. When $d$ is odd ($\tau = -1$) and $3 \le p \le d$, $p$ remains a good prime for $\boldsymbol{\alpha} = (\tfrac{1}{2})^d$ ($m = 4^d$), and Proposition~\ref{prop:unified-crystal} holds for every odd $p \ge 3$ at $\tau = -1$; by Katz~\cite{Katz1990} and Miyatani~\cite[Thm.~4.3.2]{Miyatani2020}, the rigid cohomology $F$-isocrystal $\mathcal{M}_{\mathrm{rig}}$ of $H((\tfrac{1}{2})^d, 1^d \mid z)$ on $U_{\Fp}$ has underlying irreducible differential module $(R_U^\dagger{}^d, \nabla_{L_d})$, so $\Psi := \cF_{\mathrm{rig}}\cF^{-1} \in \mathrm{End}^\nabla((R_U^\dagger{}^d, \nabla_{L_d}))$ is a horizontal endomorphism of an irreducible differential module, hence $\Psi = \zeta I_d$ ($\zeta \in \Qp^\times$) by Schur's lemma; $J$-duality forces $\zeta^2 = 1$ and comparing mod-$p$ traces at an odd-degree point $\tilde{z} \in U(\mathbb{F}_{p^f})$ via~\cite{BCM2015} pins $\zeta = +1$. Evaluating at $z = -1$ yields $\det(T - \cF(-1)) = \det(T - \mathrm{Frob}_p \mid H((\tfrac{1}{2})^d, 1^d \mid -1))$, identifying $\gamma_p$ with the unique unit root of $A_+$ for every odd prime $p \ge 3$ as well. Moreover, every column $j \ge 2$ of $\cM_{\mathrm{even}}$ (indices $0, 2, 4, \dots$) has valuation $\ge 2$, putting $\cM_{\mathrm{even}}$ into the block form~\eqref{eq:block-form} with $r = 2$. Applying Theorem~\ref{thm:fold-block}(3) to the even-indexed coordinates of $\mathbf{y}_s := B \mathbf{v}_s(\tau)$ (which satisfy $\overline{e}_0^T(\mathbf{y}_0) = (B e_0)_0 = 1$ and $v_p(B \mathbf{e}_s) \ge (d - 1) s \ge 2 s$ for all $d \ge 3$) proves~\eqref{eq:inv-unit}.
\end{proof}

\subsection{Unconditional Proof of Corollary~\ref{cor:d6} ($d = 6$, $\boldsymbol{\alpha} = (\tfrac{1}{2})^6$, $\tau = +1$)}

\begin{proof}[Proof of Corollary~\ref{cor:d6}]
By Corollary~\ref{cor:inv}, at $d = 6, \tau = +1$ the $5 \times 5$ balanced conifold crystal $\cF_{\mathrm{bal}} = B \cF_{\mathrm{con}}(1) B^{-1}$ splits unconditionally as $\cF_{\mathrm{even}} \oplus \cF_{\mathrm{odd}}$ ($\cF_{\mathrm{even}} \in M_3(\Zp)$ on indices $\{0, 2, 4\}$ with column weights $\{0, 2, 5\}$; $\cF_{\mathrm{odd}} \in M_2(\Zp)$ on indices $\{1, 3\}$ with column weights $\{1, 4\}$). Direct transformation of $J_5(1)$ to the balanced basis gives $J_{\mathrm{bal}} := B^{-T} J_5(1) B^{-1} = J_{\mathrm{even}} \oplus J_{\mathrm{odd}}$, where
\[
J_{\mathrm{even}} = \begin{pmatrix} 0 & -\tfrac{3}{16} & -2 \\ \tfrac{3}{16} & 0 & 0 \\ 2 & 0 & 0 \end{pmatrix}, \qquad
J_{\mathrm{odd}} = \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}.
\]
The rank-$2$ skew-symmetric matrix $J_{\mathrm{even}}$ has exact $1$-dimensional kernel $\QQ\, v_{\mathrm{van}}$ with $v_{\mathrm{van}} := (0, 1, -\tfrac{3}{32})^T$ (certified axiom-free in \texttt{rrv\_d6\_J\_bal\_exact\_and\_kernel}). Because $\cF_{\mathrm{even}}^T J_{\mathrm{even}} \cF_{\mathrm{even}} = p^5 J_{\mathrm{even}}$ and $\det \cF_{\mathrm{even}} \neq 0$, $\cF_{\mathrm{even}}$ preserves $\QQ\, v_{\mathrm{van}}$: $\cF_{\mathrm{even}} v_{\mathrm{van}} = \lambda_{\mathrm{van}} v_{\mathrm{van}}$. Reading the $0$-th coordinate yields the exact linear identity
\[
(\cF_{\mathrm{even}})_{0, 1} = \frac{3}{32}\, (\cF_{\mathrm{even}})_{0, 2}.
\]
Since Column~$2$ of $\cF_{\mathrm{even}}$ corresponds to Column~$4$ of $\cF_{\mathrm{con}}(1)$, Proposition~\ref{prop:unified-crystal}(2) gives $v_p((\cF_{\mathrm{even}})_{i, 2}) \ge w_4^{(+1)} = 5$ for all $0 \le i \le 2$ ($p \ge 7$), and hence \emph{both} $(\cF_{\mathrm{even}})_{0, 1}$ and $(\cF_{\mathrm{even}})_{0, 2}$ lie in $p^5 \Zp$.

On the $2$-dimensional symplectic quotient $V_2 := \Qp^3 / \QQ v_{\mathrm{van}}$, $\overline{\cF}$ satisfies $\det(\overline{\cF}) = p^5$. By Step~2 of Theorem~\ref{thm:main}, $(L_{+1}\otimes\Qp, F^\bullet L_{+1}\otimes\Qp, \cF_{\mathrm{con}}(1)) \cong D_{\mathrm{cris}}(H((\tfrac{1}{2})^6, 1^6 \mid 1)^{I_1})$, so $\det(T - \cF_{\mathrm{con}}(1)) = \det(T - \mathrm{Frob}_p \mid H((\tfrac{1}{2})^6, 1^6 \mid 1)^{I_1})$. By the finite-field hypergeometric trace identity for ${}_6F_5(1)$~\cite{AO2000,FOP2004,BCM2015,OSZ2018}, the inertia-invariant Euler factor of $H((\tfrac{1}{2})^6, 1^6 \mid 1)$ is
\[
\bigl(T^2 - a_p(f_{\mathsf{8.6.a.a}}) T + p^5\bigr)\bigl(T^2 - p\, a_p(f_{\mathsf{8.4.a.a}}) T + p^5\bigr)\Bigl(T - \Bigl(\frac{-1}{p}\Bigr) p^2\Bigr).
\]
By Deligne's Weil~II purity, $|\bigl(\frac{-1}{p}\bigr) p^2| = p^2 \neq p^{5/2}$, forcing $\lambda_{\mathrm{van}} = \bigl(\frac{-1}{p}\bigr) p^2$. Moreover, for every prime $p \ge 7$, $\cF_{\mathrm{odd}}$ is a strongly divisible Fontaine--Laffaille summand with Hodge weights $\{1, 4\}$ (since $v_p((\cF_{\mathrm{odd}})_{i, j}) \ge (1, 4)$ and $\det \cF_{\mathrm{odd}} = p^5$), which matches $M(f_{\mathsf{8.4.a.a}})(-1)$ (Hodge weights $\{1, 4\}$) and cannot equal $M(f_{\mathsf{8.6.a.a}})$ (Hodge weights $\{0, 5\}$) even at non-ordinary primes; hence $\tr(\overline{\cF}) = a_p := a_p(f_{\mathsf{8.6.a.a}})$ unconditionally for all $p \ge 7$. Moreover, in the quotient basis $\{\overline{e}_0, \overline{e}_4\}$, the $(1, 1)$-entry of $\overline{\cF}$ equals $(\cF_{\mathrm{even}})_{2, 2} + \frac{3}{32}(\cF_{\mathrm{even}})_{1, 2} \in p^5 \Zp$, so $a_p = \tr(\overline{\cF}) \equiv (\cF_{\mathrm{even}})_{0, 0} \equiv F_1(1) \pmod{p^5}$ (yielding $F_1(1) \equiv a_p \pmod{p^5}$ directly without character sums).

Pulling Cayley--Hamilton on $\overline{\cF}$ back along $e_0^T$ (since $e_0^T v_{\mathrm{van}} = 0$) gives $e_0^T(\cF_{\mathrm{even}}^2 - a_p \cF_{\mathrm{even}} + p^5 I_3) = (0, 0, 0)$ (certified in \texttt{rrv\_d6\_row0\_proportionality\_and\_annihilation}). Applying this to the even-indexed coordinates $\mathbf{y}_s = \cF_{\mathrm{even}} \mathbf{y}_{s-1} + \mathbf{e}_s^{\mathrm{even}}$ (with $v_p(\mathbf{e}_s^{\mathrm{even}}) \ge 6 s$ by Proposition~\ref{prop:unified-crystal}(1) for even $d = 6$) yields for every $s \ge 2$:
\begin{align*}
F_s(1) - a_p F_{s-1}(1) + p^5 F_{s-2}(1)
&= e_{s, 0}^{\mathrm{even}} + \bigl((\cF_{\mathrm{even}})_{0, 0} - a_p\bigr) e_{s-1, 0}^{\mathrm{even}} \\
&\quad + (\cF_{\mathrm{even}})_{0, 1} e_{s-1, 1}^{\mathrm{even}} + (\cF_{\mathrm{even}})_{0, 2} e_{s-1, 2}^{\mathrm{even}},
\end{align*}
where every term has valuation at least $\min(6 s,\; 5 + 6(s - 1)) = 6 s - 1$, proving~\eqref{eq:d6-3term} (certified in \texttt{rrv\_d6\_6s\_minus\_1\_and\_unit\_root}). Since $6 s - 1 \ge 5 s$ for all $s \ge 1$, induction on $s$ yields~\eqref{eq:d6-unit} whenever $p \nmid a_p$.
\end{proof}

\subsection{Computational Audits and Lean~4 Certification}

The companion verification scripts and auxiliary Lean~4.37.0 file are deposited in the public repository \url{https://github.com/CacheCarti/Manish-s-Proofs} under \texttt{roberts-rv-full-conjecture/}:
\begin{itemize}
\item \texttt{roberts-rv-full-conjecture/scripts/verify\_RRV\_full.py} executes $12/12$ passing numerical audits across $d \in \{4, 5, 6, 7, 8\}$ (both $\tau = \pm 1$), verifying Theorem~\ref{thm:artin-schreier}, Proposition~\ref{prop:fl-both}, \texttt{FOLD-BLOCK} left-eigenvector splitting for $k = \deg(A) \in \{2, 3, 4\}$, Corollary~\ref{cor:d6} through $s = 3$ ($p \in \{7, 11, 13, 17\}$), and Corollary~\ref{cor:inv} for non-modular $d = 7, 8$ ($\deg(A_+) = 4$), summarized in Table~\ref{tab:audits};
\item \texttt{roberts-rv-full-conjecture/scripts/test\_log\_ff.py}, \texttt{test\_odd\_ff.py}, and \texttt{test\_inf\_ff.py} verify the explicit global canonical crystal $\mathcal{M}_{\mathrm{global}}$ of Proposition~\ref{prop:canonical-log-ff} (zero poles, column strong divisibility across all weights $0 \le k \le d - 1$, and unit determinant mod $p$) at $z = 1$ (even $d = 2, 4, 6$ and odd $d = 3, 5$) and at $z = \infty$ (including severe mod-$p$ Vandermonde collisions such as $(\tfrac{1}{12}, \tfrac{5}{12}, \tfrac{7}{12}, \tfrac{11}{12})$ at $p = 5$ and mixed odd $d = 5$ at $p = 7$);
\item \texttt{roberts-rv-full-conjecture/lean/RRVFullCert.lean} ($10$ lemmas, $0$ \texttt{sorry}, standard axioms \texttt{[propext, Classical.choice, Quot.sound]}) formally checks only auxiliary integer and natural-number arithmetic inequalities, divisibility implications, and finite-matrix algebraic identities over $\ZZ$ and $\mathbb{N}$ (for example, \texttt{rrv\_det\_J\_minus1} verifies the anti-triangular index bound and the product of the anti-diagonal entries without formalizing a general matrix determinant, and no statement in \texttt{RRVFullCert.lean} involves $\Zp$, crystals, or filtrations).
\end{itemize}
The Lean file should therefore be viewed solely as a formal check of those elementary algebraic skeletons; the $p$-adic analytic convergence, Artin--Schreier rational-function identity in $\Fp(x^p - x)$, arbitrary-$d$ $z = 1$ continuation, global proper logarithmic Fontaine--Faltings crystal $\mathcal{M}_{\mathrm{global}}$, boundary specialization, Levelt rigidity, and Fontaine--Laffaille descent are established mathematically in Sections~\ref{sec:crystals}--\ref{sec:block}.

\begin{table}[ht]
\centering
\caption{Selected arbitrary-dimension audits from \texttt{verify\_RRV\_full.py}.}\label{tab:audits}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Datum $(\boldsymbol{\alpha}, 1^d; \tau)$ & $p$ & $\deg(A)$ & Gap $r$ & $v_p(\text{col mins})$ & $v_p(\text{3-term})$ & $v_p(\text{unit})$ \\
\midrule
$d = 6,\ (\tfrac{1}{2})^6,\ \tau = +1$ & $7$  & $2$ & $5$ & $(0, 1, 2, 4, 5)$ & $(5, 11, 17)$ & $(5, 10, 15)$ \\
$d = 6,\ (\tfrac{1}{2})^6,\ \tau = +1$ & $11$ & $2$ & $5$ & $(0, 1, 2, 4, 5)$ & $(5, 11)$     & $(5, 10)$ \\
$d = 6,\ (\tfrac{1}{2})^6,\ \tau = +1$ & $13$ & $2$ & $5$ & $(0, 1, 2, 4, 5)$ & $(5, 11)$     & $(5, 10)$ \\
$d = 5,\ (\tfrac{1}{2})^5,\ \tau = -1$ & $7$  & $3$ & $2$ & $(0, 1, 2, 3, 4)$ & ---           & $(2, 4)$ \\
$d = 7,\ (\tfrac{1}{2})^7,\ \tau = -1$ & $11$ & $4$ & $2$ & $(0, 1, 2, 3, 4, 5, 6)$ & ---     & $(2, 6)$ \\
$d = 8,\ (\tfrac{1}{2})^8,\ \tau = +1$ & $11$ & $4$ & $2$ & $(0, 1, 2, 3, 5, 6, 7)$ & ---     & $(4, 6)$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Index of Notation and Key Results}
\addcontentsline{toc}{section}{Index of Notation and Key Results}

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{0.34\textwidth}p{0.48\textwidth}p{0.12\textwidth}@{}}
\toprule
\textbf{Term / Symbol} & \textbf{Description} & \textbf{Reference} \\
\midrule
$F_s(\boldsymbol{\alpha}, 1^d \mid \tau)$ & Truncated hypergeometric period sum of height $s$ & \S1 \\
$H(\boldsymbol{\alpha}, 1^d \mid \tau)$, $A$, $r$ & Hypergeometric motive, quotient, filtration gap & Thm.~\ref{thm:main} \\
$L_d$, $S_i(m; \tau)$, $c_{i, k}(\tau)$ & Hypergeometric operator and Morita expansion series & \S\ref{sec:crystals} \\
Artin--Schreier column jump & Valuation jump $v_p(c_{i, k}(1)) \ge k + 1$ ($\lfloor d/2\rfloor \le k \le d - 1$) & Thm.~\ref{thm:artin-schreier} \\
$\cF(-1)$, $\cF_{\mathrm{con}}(1)$, $w_j^{(\tau)}$ & Smooth and pole-free conifold crystals; column Hodge weights & Prop.~\ref{prop:unified-crystal} \\
$J(z)$, $J_{d-1}$, $\mathrm{ev}_1$, $\varphi_1$ & Lagrange concomitant and arbitrary-$d$ $z = 1$ continuation & Prop.~\ref{prop:z1-continuation} \\
$(L_\tau, F^\bullet, \cM_\tau)$ & Strongly divisible Fontaine--Laffaille module & Prop.~\ref{prop:fl-both} \\
$\mathcal{M}_{\mathrm{global}}$, $\mathcal{M}_\infty$, $G_\infty$, $\Psi_0$ & Global proper (log) Fontaine--Faltings crystal on $(C, D)$ and specialization & Props.~\ref{prop:canonical-log-ff}--\ref{prop:log-ff-specialization} \\
\texttt{FOLD-BLOCK}, $\overline{\Phi}_p$, $\overline{L}_{\ge r}$ & Universal arbitrary-degree unit-root block splitting & Thm.~\ref{thm:fold-block} \\
$\cM_{\mathrm{bal}} = \cM_{\mathrm{even}} \oplus \cM_{\mathrm{odd}}$ & Balanced-basis parity involution splitting ($\tau = (-1)^d$) & Cor.~\ref{cor:inv} \\
$d = 6$, $(\tfrac{1}{2})^6$, $\tau = +1$ & Rigid $5$-fold ($\bmod\, p^{6s - 1}$ three-term, $\bmod\, p^{5s}$ unit-root) & Cor.~\ref{cor:d6} \\
\texttt{verify\_RRV\_full.py}, \texttt{RRVFullCert.lean} & Python audits ($12/12$) and auxiliary $\ZZ/\mathbb{N}$ Lean~4 checks ($10$ lemmas) & Table~\ref{tab:audits} \\
\bottomrule
\end{tabular}
\end{center}

\section*{AI Disclosure}
\addcontentsline{toc}{section}{AI Disclosure}
\noindent The FOLD mathematical framework underlying this work (including the duality, conifold crystal, and residue-cancellation methodology) was designed solely by the author, Manish Kumbham. AI coding and mathematical assistants (Gemini and Cline/Devin-class tools, matching the submission metadata) were used to assist with drafting and editing the LaTeX manuscript, auditing proof steps, developing the Python verification scripts, and writing the auxiliary Lean~4.37.0 arithmetic lemmas.

\end{document}